\documentclass[11pt]{amsart}
\usepackage{ifpdf}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifpdf
  \usepackage[expansion=false]{microtype}
\fi
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\ifpdf
  \usepackage[dvipsnames]{xcolor}
  \usepackage[unicode=true,colorlinks=true,linkcolor=MidnightBlue,
    citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered=true,
    bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
  \hypersetup{
    pdftitle={Supercongruences and local splitting of hypergeometric truncations},
    pdfauthor={Yu-Tian Li and Zhi-Hong Sun},
    pdfsubject={Finite polynomial identities, supercongruences, local root fields, and ramification}}
\else
  \usepackage{nameref}
  \providecommand{\texorpdfstring}[2]{#1}
  \providecommand{\href}[2]{#2}
\fi
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\vp}{v_p}
\newcommand{\Car}{\mathcal C}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\title[Supercongruences and local splitting]{Supercongruences and local splitting of hypergeometric truncations}
\author{Yu-Tian Li}
\address[Yu-Tian Li]{School of Mathematics and Statistics, Nanfang College, Guangzhou 510970, Guangdong, China}
\email{yutianlee@gmail.com}
\author{Zhi-Hong Sun}
\address[Zhi-Hong Sun]{School of Mathematics and Statistics, Huaiyin Normal University, Huaian 223300, Jiangsu, China}
\email{zhsun@hytc.edu.cn}
\date{14 November 2026, revised 29 December 2026}
\begin{document}
\begin{abstract}
Let $p$ be an odd prime. We study congruences and local roots of
hypergeometric polynomials with parameters $(1/2,s,1-s)$ truncated
at lengths $p$ and $p^e$. At length $p$, for arbitrary
$s\in\mathbb Z_p$, an exact differential identity
determines the fields and separation of the roots above each zero
modulo $p$ away from $0$ and $1$. When the boundary coefficient is
nonzero, each such zero gives two simple roots in an explicit
quadratic or trivial extension of an unramified field, and the field
generated over $\mathbb Q_p$ by all integral roots has ramification
index at most two. At length $p^e$, when the boundary coefficient
is nonzero, we compute the valuations of derivatives at integral roots
and of discriminants of local factors above residues other than $0$
and $1$. For $s=1/2$ and every fixed odd prime $p$, the ramification
indices of the fields generated by the integral roots tend to infinity
with $e$. We also determine the correction modulo $p^3$ to the finite
Clausen congruence at nonsingular zeros. Using this correction, Sun's
product congruence and finite transformations, we obtain fourteen
unweighted binomial sum evaluations and congruences with weights
$k$, $k^2$ and inverse powers of $k+1$. For three-term recurrences
we show how cancellation between two boundary terms can cause
ramification.
\end{abstract}
\maketitle

\section{Introduction}
\label{sec:introduction}

We study the values and roots of truncated hypergeometric
polynomials near their zeros modulo $p$. Such a zero can lift to a
value divisible by $p^2$ without lifting to a value divisible by
$p^3$. The correction modulo $p^3$ also contains information about
the nearby roots. At truncation length $p$, we determine their fields
and separation for arbitrary $p$-adic parameters. We also use Sun's product congruence to
evaluate finite binomial sums in four classical families.

Throughout, $p$ is an odd prime, $s\in\Zp$, and $v_p(p)=1$.
For $N\ge1$, put
\begin{equation}\label{eq:finite-periods}
 \begin{aligned}
 a_k(s)&=\frac{(1/2)_k(s)_k(1-s)_k}{(k!)^3},
 &F_{s,N}(z)&=\sum_{k=0}^{N-1}a_k(s)z^k,\\
 b_k(s)&=\frac{(s)_k(1-s)_k}{(k!)^2},
 &Q_{s,p}(t)&=\sum_{k=0}^{p-1}b_k(s)t^k.
 \end{aligned}
\end{equation}
Here $(u)_0=1$ and $(u)_k=u(u+1)\cdots(u+k-1)$ for $k\ge1$.
These coefficients belong to $\Zp$, since
$(u)_k/k!=(-1)^k\binom{-u}{k}\in\Zp$ for $u\in\Zp$.
Congruences of polynomials are coefficientwise, and
$\theta=z\,d/dz$. A nonsingular
parameter is one whose reduction differs from $0$ and $1$.
Every zero of $F_{s,p}$ modulo $p$ at such a parameter is double
(Proposition~\ref{prop:doublezeros}). Define
\begin{equation}\label{eq:shifted-parameter}
 r=\langle-s\rangle_p,\qquad
 s'=\frac{s+r}{p},\qquad
 c'=s'(1-s'),
\end{equation}
where $\langle-s\rangle_p$ is the least nonnegative residue of $-s$.

\subsection{Local roots and ramification}

Let $\lambda_0\in\Zp$ satisfy
$\lambda_0(1-\lambda_0)\in\Zp^\times$ and
$F_{s,p}(\lambda_0)\equiv0\pmod p$.
If $c'\ne0$, there are exactly two roots $\alpha,\beta$
in $\overline{\mathbb Q}_p$ reducing to $\bar\lambda_0$, and
\begin{equation}\label{eq:intro-exact-splitting}
 \begin{gathered}
 \mathbb Q_p(\alpha)=\mathbb Q_p(\beta)
 =\mathbb Q_p\!\left(\sqrt{c'\lambda_0(1-\lambda_0)}\right),\\
 v_p(\alpha-\beta)=v_p(F_{s,p}'(\alpha))
 =v_p(F_{s,p}'(\beta))=1+\tfrac12v_p(c').
 \end{gathered}
\end{equation}
If $c'=0$, the residue disc contains one double root in
$\mathbb Q_p$. Theorem~\ref{thm:complete-local-splitting} proves
the same statements over every finite unramified extension of
$\mathbb Q_p$. With $n=\min\{r,p-1-r\}$ and $c'\ne0$,
the polynomial has exactly $n$ integral roots, all simple, and
the field they generate has ramification index at most two
(Corollary~\ref{cor:integral-roots}).
Theorem~\ref{thm:quadratic-lift} gives a quadratic equation over
the residue field for the next digits of roots above a nonsingular zero.

At length $p^e$, the same identity gives derivative and
discriminant valuations above nonsingular residues when the boundary
coefficient at length $p^e$ is nonzero
(Theorem~\ref{thm:prime-power-roots}). An analogous quadratic field
formula holds at nonsingular zeros of multiplicity two
(Corollary~\ref{cor:prime-power-double}). As the truncation length
increases, the ramification indices can grow without bound.
Fix an odd prime $p$ and let $L_e$ be the field generated over $\Q_p$
by all integral roots of $F_{1/2,p^e}$. Corollary~\ref{cor:prime-power-unbounded}
gives
\begin{equation}\label{eq:intro-unbounded-ramification}
 e(L_e/\Q_p)\ge
 \begin{cases}
  (3^e-1)/(2e), & p=3,\\[2pt]
  \bigl(2(p^e-1)/(p-1)-1\bigr)/e, & p\ge5.
 \end{cases}
\end{equation}
For $p=3$ all integral roots reduce to $1$, so the factor $1-z$
in the differential identity contributes to the bound.

For three-term Ap\'ery-like recurrences, the truncation has two
boundary terms. Their cancellation can produce ramified roots
even when the individual boundary coefficients are units.
Section~\ref{sec:three-term-splitting} gives a finite test for
this cancellation. An example from the recurrence for $\zeta(2)$
gives the field $\mathbb Q_7(\sqrt{-7})$ and root separation of
valuation $3/2$.

\subsection{Congruences modulo \texorpdfstring{$p^3$}{p cubed}}

The vanishing modulo $p^2$ in the four binomial families, and
the accompanying first-moment vanishing modulo $p$, are due to
Sun \cite[Lemma~2.2 and Theorem~2.1]{Sun2026ProductsI}; see also
\cite[Theorem~2.3 and Corollary~2.2]{Sun2015} for divisibility by
$p^2$ and \cite[Theorem~4.1]{Sun2013Legendre} for the
signature-six case. Sun's product congruence and moment relation
\cite[Theorems~2.1 and~2.2]{Sun2026ProductsII} give the lifting
formulas in Corollaries~\ref{thm:binomial-lift} and~\ref{thm:lift}.
They relate an unweighted sum modulo $p^3$ to a known weighted
congruence modulo $p^2$ and a sum with a factor $1/(k+1)$ modulo $p$.
We use this relation in both directions.

The finite Clausen congruence is
\[
 Q_{s,p}(t)^2\equiv F_{s,p}(4t(1-t))\pmod{p^2}.
\]
We cite it from Sun's monograph
\cite[Theorem~21.35, pp.~308--309]{SunMonograph2025}.
If $Q_{s,p}(t)\equiv0\pmod p$ and $t(1-t)(1-2t)$ is a unit,
Theorem~\ref{thm:defect} gives the correction
\begin{equation}\label{eq:intro-defect}
 F_{s,p}(4t(1-t))\equiv Q_{s,p}(t)^2
 -\frac{c' p^2}{t(1-t)Q_{s,p}'(t)^2}
 \pmod{p^3}.
\end{equation}
Here $t$ may lie in the ring of integers of an unramified
extension, provided that $4t(1-t)\in\Zp$.
For $s=1/2,1/3,1/4,1/6$ and $p>3$, the shift permutes $s$
and $1-s$, so $c'=s(1-s)$. The shift is essential for
general $s$.

In the applications we evaluate $Q_{s,p}'(t)$ in
\eqref{eq:intro-defect} or the corresponding second moment
$(\theta^2 F_{s,p})(\lambda)$. Finite quadratic and cubic
transformations then transfer one calculation to several sums.
Two cubic coefficient calculations yield the evaluations with
denominators $648$, $66^3$, $16$, $256$, $-144$ and $54000$.
At level five we use rational substitutions to reduce the derivative
calculation to coefficient extraction. At level seven we deform the
Klein quartic to compute the signed Hasse derivative.
For denominator $1458$, cancellation in
the lifting formula gives vanishing modulo $p^3$. The finite identities and
coefficient calculations are elementary. We state explicitly
where an application uses complex multiplication (CM) or
Cartier functoriality.

Table~\ref{tab:conjecture-coverage} records the scope of fourteen
distinct unweighted evaluations. The comparisons with
Ap\'ery-like sums in \cite[Conjectures~4.17(ii) and~4.20(ii)]{LSun2020}
are outside these statements. In Conjecture~4.20(ii), the component
with denominator $12^3$ corresponds to $\lambda=1$, where our
double-zero argument does not apply. At level five, the four inert
cases complement the ordinary cases proved in
\cite[Corollary~1.19]{LBeukers} and
\cite[Theorem~1.6, $m=5$]{LSunYe}.
\begin{table}[htbp]
\caption{Unweighted evaluations and their relation to earlier conjectures.}
\label{tab:conjecture-coverage}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.45\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}@{}}
\toprule
Conjecture & Scope & Result \\
\midrule
\cite[Conj.~4.8(ii)]{LSun2020}
& Both sums and all three inert residue classes
& Corollary~\ref{L7:cubic-sums} \\
\cite[Conj.~4.9(ii)]{LSun2020}
& Both sums, for every $p>3$ with $p\equiv2\pmod3$
& Theorem~\ref{C49:main} \\
\cite[Conj.~4.17(ii)]{LSun2020}
& Three binomial components; the normalized signature-six comparison excludes $47$
& Theorem~\ref{L7:main}, Corollary~\ref{L7:sum81} \\
\cite[Conj.~4.19(ii)]{LSun2020}
& Both sums, with denominators $-144$ and $54000$
& Corollary~\ref{C419:main} \\
\cite[Conj.~4.20(ii)]{LSun2020}
& Components with denominators $648$ and $66^3$
& Corollaries~\ref{cor:sum648}, \ref{C420:66} \\
\cite[Conj.~4.25]{LSun2020}
& Complete statement
& Theorem~\ref{L7:main} \\
\cite[Conj.~5.26]{LSun2022}
& Four inert cases; ordinary cases previously known
& Theorem~\ref{L5:theorem} \\
\cite[Conj.~6.9]{LSunDomb2015}
& Complete statement, with denominator $1458$
& Corollary~\ref{C1458:vanishing} \\
\bottomrule
\end{tabular}
\end{table}

Sun's product congruence and the identities in
\cite[Theorem~2.2]{Sun2026ProductsII}
also give evaluations modulo $p$ with weights $k$, $k^2$, and
$(k+1)^{-1},(k+1)^{-2},(k+1)^{-3}$. We state them alongside the
corresponding unweighted evaluations.
For the cubic sum with weight $1/(k+1)$ and denominator $1$,
we prove the three cases modulo $p$ in
\cite[Conjecture~5.20]{LSun2022}. For denominators $16$ and $256$,
we prove the reductions modulo $p$ of the corresponding cases of
Conjectures~5.9 and~5.10 in the same paper. The stronger assertions
modulo $p^2$ are outside our scope. For denominator $-1024$,
Corollary~\ref{L5:reciprocal} gives the four inert cases of the first
congruence in \cite[Conjecture~5.27]{LSun2022}.
For $648$, the supersingular evaluation
complements Sun's ordinary evaluation
\cite[Theorem~5.3]{Sun2026ProductsII}.

\subsection{Related work and organization}

The finite Clausen congruence follows from Z.-W.~Sun
\cite[Theorem~3.2]{SunZW2014}. Z.-H.~Sun
\cite[Theorem~2.2]{Sun2015} proves it by a finite convolution
identity and divisibility of the omitted terms. Mao and Pan
\cite[Theorem~2.2, equation~(2.7)]{MaoPan} explicitly give its
coefficientwise form.
El-Guindy--Ono \cite{ElGuindyOno} relate Hasse invariants to
squares in the Clausen elliptic family.
The input with denominator $72$ in Subsection~\ref{sec:sum648}
is due to Wang--Z.-W.~Sun
\cite[Theorem~5.2, equation~(5.15)]{WangSun2021}.
For denominators $16$ and $256$, the weighted inputs follow from
Guillera--Zudilin's finite Wilf--Zeilberger proof
\cite[Main theorem, equation~(10)]{C49GuilleraZudilin} and Long's
terminating identity \cite[Lemma~4.2]{C49Long}, respectively.
For weighted sums at CM parameters, we use
Chisholm--Deines--Long--Nebe--Swisher \cite{LCDLNS} and
Babei--Roy--Swisher--Tobin--Tu
\cite[Theorems~2.1 and~2.2]{BRSTT}.
The level-five input has an elementary telescoping proof
\cite[Theorem~3]{LZudilin}.

The quadratic invariant is standard symmetric-square algebra.
For three-term recurrences with integer parameters and integer
sequences, Babanskyy \cite[Section~2]{Babanskyy} gives the finite
invariant, exact truncation residual, degree-$p$ boundary coefficient
and lifting modulo $p^2$. Specializing the operator formally at
$(a,b,c)=(1,s(1-s),0)$ and $t=z/4$ gives the operator used here.
Our local field and ramification
results use the full boundary identity, including its principal
unit factor. The three-term extension retains the additional
boundary term and its possible cancellation.

Several recent preprints of Pineda Montoya and
Men{\dj}u\v{s}i\'c also treat sums in Table~\ref{tab:conjecture-coverage}.
For denominators $1$, $4096$ and $81$, see \cite[Theorem~A]{PMpair},
where the sum with denominator $4096$ includes the factor
$(-1)^{(p-1)/2}$. Theorem~D of the same paper treats $16$ and $256$.
For $648$ and $66^3$, see \cite[Theorem~F]{PMtransfer} for $p\ne11$.
Corollary~\ref{cor:sum648} also covers $p=11$ for $648$.

Pineda Montoya and Men{\dj}u\v{s}i\'c obtain the congruence for $1458$
under a transfer comparison hypothesis \cite[Corollary~28.4]{PMperiods}.
In Section~\ref{sec:cancellation1458} it follows from cancellation in
the weighted lifting formula. For the sum $U_p$ with denominator $63$,
they obtain the three values in Theorem~\ref{L7:main} by a pullback
from the Fermat curve of degree seven \cite[Theorem~14.9]{PMperiods}.
Our proof computes the signed derivative by
differentiating a polynomial identity for a family of plane quartics.
For linear weights at $-3969$ and $-3375$, Pineda Montoya
\cite[Theorem~D]{Pstationary} gives congruences modulo $p^3$ for
$p>7$. We need only the reductions modulo $p^2$.
For related reciprocal weights, see \cite[Corollary~C]{Pblocks},
\cite[Section~7]{PMpair} and \cite[Theorem~C]{PMweights}.

Iterated shifts belong to Dwork's theory \cite{Dwork1973}.
Beukers' modular method \cite{LBeukers} and the \mbox{results} on
excellent Frobenius lifts of Beukers--Vlasenko
\cite[Theorems~7.3 and~7.15]{BV} give related supercongruence
methods; the latter require invertible Hasse--Witt determinants.
Our root calculations apply at Hasse zeros.
Caruso--F\"urnsinn--Vargas-Montoya--Zudilin \cite{CFVZ2026}
study Galois groups of generating series reduced modulo $p$;
here the fields are generated by roots of finite polynomials
over $\Q_p$.

Sections~\ref{sec:binomial-lifting}--\ref{sec:clausen-defect}
give Sun's binomial lifting formula, the exact differential
identity, the Clausen correction, and finite transformations.
Sections~\ref{sec:local-splitting}--\ref{sec:three-term-splitting}
determine local fields and ramification.
The arithmetic evaluations occupy
Sections~\ref{sec:coefficient-applications}--\ref{L7:section},
with the Cartier calculation included in the level-seven proof.
Section~\ref{sec:arithmetic-roots} records the resulting local
root fields at the arithmetic parameters.

\section{Sun's product congruence and binomial lifting}
\label{sec:binomial-lifting}

Choose one row of Table~\ref{tab:binomial-families} and use its
sequence $C_k$ and constants $D,H$ throughout this section.
\begin{table}[ht]
\centering
\caption{The four binomial sequences and their constants.}
\label{tab:binomial-families}
\renewcommand{\arraystretch}{1.95}
\begin{tabular}{@{}lrr@{}}
\toprule
$C_k$ & $D$ & $H$\\
\midrule
$\displaystyle\binom{2k}{k}^{3}$ & $64$ & $16$\\
$\displaystyle\binom{2k}{k}^{2}\binom{3k}{k}$ & $108$ & $24$\\
$\displaystyle\binom{2k}{k}^{2}\binom{4k}{2k}$ & $256$ & $48$\\
$\displaystyle\binom{2k}{k}\binom{3k}{k}\binom{6k}{3k}$ & $1728$ & $240$\\
\bottomrule
\end{tabular}
\end{table}

For $j=0,1,2$, write
\[
 S_j(M)=\sum_{k=0}^{p-1}\frac{k^jC_k}{M^k},\qquad
 T(M)=\sum_{k=0}^{p-2}\frac{C_k}{M^k(k+1)},
\]
where the $k=0$ term in $S_0$ is $1$.
If $p>3$ and $p\nmid MH$, Sun's product congruence
\cite[Theorem~2.1]{Sun2026ProductsII} and the linear relation
\cite[Lemma~2.2]{Sun2026ProductsII} give
\begin{align}
 S_0(M)T(M)
 &\equiv S_0(M)^2-\frac{M-D}{H}S_1(M)^2+p^2
 \pmod{p^3},\label{eq:binomial-product}\\
 T(M)
 &\equiv 2S_0(M)+\frac DH S_1(M)
              -\frac{2(M-D)}H S_2(M)
 \pmod{p^3}.\label{eq:binomial-integral-moment}
\end{align}
For the four rows, set $s=1/2,1/3,1/4,1/6$, respectively.
In the cited results take $a=-s$ and $m=4M/D$.
The identities $C_k=D^ka_k(s)$ and $s(1-s)=H/D$ give the displayed
formulas. Since $s'\in\{s,1-s\}$, the quotient involving
the shifted parameter in Sun's product congruence equals $1$.

\begin{corollary}\label{thm:binomial-lift}
Let $p>3$ be prime, let $M$ be an integer with
$p\nmid M(M-D)$, and suppose $S_0(M)\equiv0\pmod p$.
Then
\[
 S_0(M)\equiv0\pmod{p^2},\qquad
 S_1(M)\equiv0\pmod p,\qquad S_2(M)\not\equiv0\pmod p,
\]
and
\begin{equation}\label{eq:binomial-moment}
 2S_0(M)S_2(M)\equiv S_1(M)^2-\frac{Hp^2}{M-D}\pmod{p^3}.
\end{equation}
If $A\in\Zp^\times$, $B,\rho\in\Zp$, and
\begin{equation}\label{eq:binomial-weighted}
 AS_1(M)+BS_0(M)\equiv\rho p\pmod{p^2},
\end{equation}
then
\begin{equation}\label{eq:binomial-weighted-lift}
 S_0(M)\equiv\frac{p^2}{2S_2(M)}
 \left(\frac{\rho^2}{A^2}-\frac H{M-D}\right)\pmod{p^3}.
\end{equation}
The formula uses only $S_2(M)\bmod p$ and allows $\rho\equiv0\pmod p$.
\end{corollary}
\begin{proof}
For the fourth row at $p=5$, all $C_k$ with $1\le k<5$ are
divisible by $5$, so $S_0(M)\equiv1\pmod5$.
The hypothesis excludes this case, and $H$ is a unit otherwise.

The congruences $S_0(M)\equiv0\pmod{p^2}$ and
$S_1(M)\equiv0\pmod p$ follow from Sun
\cite[Lemma~2.2 and Theorem~2.1]{Sun2026ProductsI}.
The former also appears in
\cite[Theorem~2.3 and Corollary~2.2]{Sun2015}.
For the fourth row, both congruences are already contained in
\cite[Theorem~4.1, p.~194]{Sun2013Legendre}.
The moment congruence \eqref{eq:binomial-moment} is the specialization
of \cite[Theorem~2.2, equation~(2.3)]{Sun2026ProductsII} given above.

Since $S_2(M)=(\theta^2F_{s,p})(D/M)$, the double-zero assertion
of Proposition~\ref{prop:doublezeros} gives $S_2(M)\not\equiv0\pmod p$.
Finally, $S_0(M)\equiv0\pmod{p^2}$ and
\eqref{eq:binomial-weighted} give
$S_1(M)\equiv\rho p/A\pmod{p^2}$.
Substitution in \eqref{eq:binomial-moment} proves
\eqref{eq:binomial-weighted-lift}.
\end{proof}

Equation~\eqref{eq:binomial-integral-moment} gives
\[
 T(M)\equiv-\frac{2(M-D)}H S_2(M)\not\equiv0\pmod p.
\]
With the weighted hypothesis \eqref{eq:binomial-weighted},
the product congruence \eqref{eq:binomial-product} also gives
\begin{equation}\label{eq:binomial-product-lift}
 S_0(M)\equiv\frac{p^2}{T(M)}
 \left(1-\frac{M-D}{H}\frac{\rho^2}{A^2}\right)\pmod{p^3}.
\end{equation}
Thus a value of $T(M)$ modulo $p$ determines $S_0(M)$ modulo $p^3$.
If $S_0(M)/p^2$ is a unit, the same formula determines $T(M)$
modulo $p$ from $S_0(M)$ modulo $p^3$.

\begin{corollary}\label{cor:binomial-cancellation}
Under the hypotheses of Corollary~\ref{thm:binomial-lift}, if
$\rho^2/A^2\equiv H/(M-D)\pmod p$, then
$S_0(M)\equiv0\pmod{p^3}$. In this case the value of
$S_2(M)\bmod p$ need not be calculated.
\end{corollary}

For the cubic row, under the hypotheses of
Corollary~\ref{thm:binomial-lift}, Sun's identities
\cite[Lemma~2.3 and the proof of Theorem~2.2]{Sun2026ProductsII}
with $a=-1/2$ and $m=M/16$ give
\begin{equation}\label{eq:cubic-inverse-powers}
 \begin{aligned}
 \sum_{k=0}^{(p-1)/2}
 \frac{\binom{2k}{k}^3}{M^k(k+1)^2}
 &\equiv6T(M),\\
 \sum_{k=0}^{(p-1)/2}
 \frac{\binom{2k}{k}^3}{M^k(k+1)^3}
 &\equiv\frac M8+24T(M)\pmod p.
 \end{aligned}
\end{equation}
Here we used $S_0(M)\equiv S_1(M)\equiv0\pmod p$.
The sums may also end at $p-2$: for $(p-1)/2<k<p-1$ their
numerators are divisible by $p^3$ and $k+1$ is a unit.
For the denominator $(k+1)^3$, extending the sum to $p-1$
subtracts $1$ modulo $p$, since
$\binom{2p-2}{p-1}/p\equiv-1\pmod p$.

Vanishing modulo $p^2$ need not imply vanishing modulo $p^3$.
For $p=5$ and the first row with $M=16$, the last two terms vanish
modulo $125$, whereas
\[
 \sum_{k=0}^{4}\frac{\binom{2k}{k}^3}{16^k}
 \equiv1+\frac12+\frac{27}{32}=\frac{75}{32}
 \equiv100\pmod{125}.
\]
Thus the sum is zero modulo $25$ but not modulo $125$, even though
$5\nmid16(16-64)$.

\section{A finite polynomial identity and the Clausen congruence}
\label{sec:finite-invariant}

Throughout this section let $s\in\Zp$ and write
\[
 F=F_{s,p},\qquad c=s(1-s),\qquad \theta=z\,d/dz.
\]

\begin{lemma}\label{lem:shifted-coefficient}
The coefficients $a_p(s)$ and $b_p(s)$ are $p$-integral. There is
$U_s\in1+p\Zp$ such that
\begin{equation}\label{eq:exact-shifted-coefficient}
 2a_p(s)=c' U_s,\qquad b_p(s)\in c'(1+p\Zp).
\end{equation}
In particular,
$2a_p(s)\equiv b_p(s)\equiv c'\pmod p$.
\end{lemma}
\begin{proof}
For $u\in\Zp$, factoring out the unique term divisible by $p$ gives
\[
 \frac{(u)_p}{p!}
 =\frac{u+\langle-u\rangle_p}{p}\,
  \frac{\displaystyle
    \prod_{\substack{0\le i<p\\i\ne\langle-u\rangle_p}}(u+i)}
       {(p-1)!}.
\]
The second factor belongs to $1+p\Zp$, since its numerator and
denominator run through the same nonzero residues modulo $p$.
For $u=1/2,s,1-s$, the first factor is $1/2,s',1-s'$,
respectively; for the last two, use
$\langle-s\rangle_p+\langle s-1\rangle_p=p-1$.
Multiplication gives the claimed relations, including when
$c'=0$.
\end{proof}

For a polynomial $f$ define
\begin{equation}\label{eq:Jdef}
 J_s[f]=(1-z)\bigl(2f\theta^2f-(\theta f)^2\bigr)
             -zf\theta f-czf^2.
\end{equation}
Put
\[
 L_s=\theta^3-z(\theta+\tfrac12)(\theta+s)(\theta+1-s).
\]

\begin{theorem}[Quadratic differential identity]\label{thm:invariant}
For every $s\in\Zp$ one has the exact identity
\begin{equation}\label{eq:Jexact}
 J_s[F](z)
 =-2p^3a_p(s)\sum_{k=0}^{p-1}\frac{a_k(s)}{p+k}z^{p+k}.
\end{equation}
In particular,
\begin{equation}\label{eq:Jcong}
 J_s[F](z)\equiv-c' p^2z^p\pmod{p^3}
 \qquad\text{in }\Zp[z].
\end{equation}
\end{theorem}
\begin{proof}
Expansion gives
\[
 L_s=(1-z)\theta^3-\tfrac32z\theta^2
               -(c+\tfrac12)z\theta-\tfrac c2z.
\]
Differentiating \eqref{eq:Jdef} and collecting terms therefore yields
\begin{equation}\label{eq:Jderivative}
 \theta J_s[f]=2fL_sf.
\end{equation}
The recurrence
\[
 k^3a_k=(k-\tfrac12)(k-1+s)(k-s)a_{k-1}
\]
cancels the coefficients of degrees $1,\ldots,p-1$ in $L_sF$, leaving
\begin{equation}\label{eq:finite-residual}
 L_sF=-p^3a_p(s)z^p.
\end{equation}
Since $J_s[F](0)=0$, coefficientwise integration of
\eqref{eq:Jderivative} proves \eqref{eq:Jexact}. For $1\le k<p$ the
denominator $p+k$ is a unit, whereas the term $k=0$ is
$-2p^2a_p(s)z^p$. Lemma~\ref{lem:shifted-coefficient} now gives
\eqref{eq:Jcong}.
\end{proof}

For $a,m\in\mathbb Z_{(p)}$ with $a(a+1)m(m-4)\not\equiv0\pmod p$,
specializing \eqref{eq:Jcong} at $s=-a$ and $z=4/m$ recovers
Sun's moment congruence
\cite[Theorem~2.2, equation~(2.3)]{Sun2026ProductsII}.
Indeed, in Sun's notation $a'=-s'$ and $S_j=(\theta^j F)(z)$.
Multiply \eqref{eq:Jcong} by $2/z$ and use
$z^{p-1}\equiv1\pmod p$.

The Gauss equation
\[
 z(1-z)y''+(1-\tfrac32z)y'-\tfrac c4y=0
\]
has symmetric-square operator $L_s$, and its solutions satisfy
$J_s[y^2]=0$. For finite truncations, the residual
\eqref{eq:finite-residual} produces the boundary term in
\eqref{eq:Jcong}. The corresponding invariant, exact residual,
degree-$p$ coefficient, and automatic lifting argument appear for
Ap\'ery-like recurrences in \cite[Lemma~2.1, Proposition~2.2,
equation~(13), and Theorem~2.3]{Babanskyy}.
Here \eqref{eq:exact-shifted-coefficient} identifies the boundary
coefficient in terms of $s'$.

For the four parameters $s=1/2,1/3,1/4,1/6$, whenever $s$ is
$p$-integral, one has $s'\in\{s,1-s\}$ and hence
$c'=c$. This follows by reducing the numerator of $ps'$
modulo the denominator of $s$.

\subsection{Double zeros and divisibility by \texorpdfstring{$p^2$}{p squared}}

\begin{proposition}[Double zeros and divisibility by $p^2$]
\label{prop:doublezeros}
Let $\mathcal O$ be the ring of integers of a finite unramified extension
of $\Q_p$. Suppose $\lambda\in\mathcal O$,
$\lambda(1-\lambda)\in\mathcal O^\times$, and
$F(\lambda)\in p\mathcal O$. Then
\begin{equation}\label{eq:automatic}
 F(\lambda)\in p^2\mathcal O,\qquad
 (\theta F)(\lambda)\in p\mathcal O,\qquad
 (\theta^2F)(\lambda)\in\mathcal O^\times.
\end{equation}
The reduction of $F$ has a zero of multiplicity exactly two at
$\bar\lambda$.
\end{proposition}
\begin{proof}
Write $\overline F(z)=u(z-\bar\lambda)^r+\cdots$, where $u\ne0$.
Since $F(0)=1$ and $\deg F<p$, we have $1\le r<p$.
The coefficient of $(z-\bar\lambda)^{2r-2}$ in
$\overline{J_s[F]}$ is
\[
 \bar\lambda^2(1-\bar\lambda)u^2
 \{2r(r-1)-r^2\}
 =\bar\lambda^2(1-\bar\lambda)u^2r(r-2).
\]
The other terms in \eqref{eq:Jdef} have higher order.
Equation~\eqref{eq:Jcong} makes this coefficient zero, so $r=2$.
Thus $(\theta F)(\lambda)\in p\mathcal O$ and
$(\theta^2F)(\lambda)\in\mathcal O^\times$.
Reducing \eqref{eq:Jcong} at $\lambda$ modulo $p^2$ gives
\[
 2(1-\lambda)F(\lambda)(\theta^2F)(\lambda)\equiv0\pmod{p^2},
\]
so $F(\lambda)\in p^2\mathcal O$.
\end{proof}

The exclusion of $\lambda\equiv1\pmod p$ is necessary. For example,
$s=-1$ gives $F_{-1,p}(z)=1-z$, and
$F_{-1,p}(1-p)=p$ is not divisible by $p^2$.

\subsection{The finite Clausen congruence}

For the next lemma, see Z.-H.~Sun
\cite[Theorem~21.35, pp.~308--309]{SunMonograph2025} with $a=-s$,
and Mao--Pan \cite[Theorem~2.2, equation~(2.7)]{MaoPan}.
The normalizations agree because
\[
 \binom{-s}{k}\binom{s-1}{k}=b_k(s),\qquad
 \binom{2k}{k}b_k(s)=4^ka_k(s).
\]
The congruence holds coefficientwise, so we may differentiate it
and evaluate it over the unramified rings used below.

\begin{lemma}[Finite Clausen congruence]\label{lem:finiteclausen}
For every $s\in\Zp$,
\begin{equation}\label{eq:finiteclausen}
 Q_{s,p}(t)^2\equiv F_{s,p}(4t(1-t))\pmod{p^2}
 \qquad\text{in }\Zp[t].
\end{equation}
\end{lemma}

\section{The Clausen congruence modulo \texorpdfstring{$p^3$}{p cubed}}
\label{sec:clausen-defect}

\subsection{The correction term}

Write $F=F_{s,p}$ and $Q=Q_{s,p}$.

\begin{theorem}\label{thm:defect}
Let $\mathcal O$ be the ring of integers of a finite unramified extension
of $\mathbb Q_p$, let $s\in\Zp$ and $t\in\mathcal O$, and suppose
\[
 \lambda=4t(1-t)\in\Zp,\qquad
 t(1-t)(1-2t)\in\mathcal O^\times,\qquad
 Q_{s,p}(t)\equiv0\pmod p.
\]
Then $Q_{s,p}'(t)\in\mathcal O^\times$ and
\begin{equation}\label{eq:defect}
 F_{s,p}(\lambda)
 \equiv Q_{s,p}(t)^2
       -\frac{c' p^2}{t(1-t)Q_{s,p}'(t)^2}
 \pmod{p^3\mathcal O}.
\end{equation}
\end{theorem}
\begin{proof}
The finite Clausen congruence gives $F(\lambda)\equiv0\pmod p$.
By Proposition~\ref{prop:doublezeros}, $\overline F$ has a double
zero at $\bar\lambda$. The change of variable $z=4t(1-t)$ has
unit derivative $4(1-2t)$ at the point in question. Hence the
identity $\overline F(4t(1-t))=\overline Q(t)^2$ shows that
$\overline Q$ has a simple zero there. Thus $Q'(t)$ is a unit.

Set $h=t(1-t)/(1-2t)$ and $M_j=(\theta^jF)(\lambda)$. Under the change
$z=4t(1-t)$ the operator $\theta$ becomes $h\,d/dt$.
Differentiating \eqref{eq:finiteclausen} gives
\begin{equation}\label{eq:clausen-jets}
 M_1\equiv2hQQ'\pmod{p^2},\qquad
 M_2\equiv2h^2Q'^2\pmod p.
\end{equation}
In the second formula all terms containing $Q$ vanish modulo $p$.
By Proposition~\ref{prop:doublezeros}, $M_0\in p^2\mathcal O$ and
$M_1\in p\mathcal O$. Hence the terms involving $M_0M_1$ and
$M_0^2$ in \eqref{eq:Jdef} vanish modulo $p^3\mathcal O$.
Evaluating \eqref{eq:Jcong} gives
\[
 (1-\lambda)(2M_0M_2-M_1^2)
 \equiv -c'p^2\lambda^p\pmod{p^3\mathcal O}.
\]
Since $\lambda\in\Zp$, we have $\lambda^p\equiv\lambda\pmod p$.
Dividing by the unit $1-\lambda$ gives the following form of
Sun's moment congruence \cite[Theorem~2.2, equation~(2.3)]{Sun2026ProductsII}.
\begin{equation}\label{eq:moment-product}
 2M_0M_2\equiv M_1^2-
       \frac{c'\lambda}{1-\lambda}p^2\pmod{p^3}.
\end{equation}
Because $Q,M_1\in p\mathcal O$ and $M_0\in p^2\mathcal O$, the
precisions in \eqref{eq:clausen-jets} suffice for substitution into
\eqref{eq:moment-product}. We obtain
\[
 4h^2Q'^2M_0\equiv4h^2Q'^2Q^2-
       \frac{c'\lambda}{1-\lambda}p^2\pmod{p^3}.
\]
Since $\lambda=4t(1-t)$ and $1-\lambda=(1-2t)^2$, division by
the unit $4h^2Q'^2$ proves \eqref{eq:defect}.
\end{proof}

\begin{remark}\label{rem:frobenius-parameter}
If instead $\lambda\in\mathcal O$ and the other hypotheses are retained,
\eqref{eq:Jcong} gives \eqref{eq:moment-product} with $\lambda^p$
in place of $\lambda$ in the numerator of the correction term.
Substitution into \eqref{eq:clausen-jets} gives
\[
 F_{s,p}(\lambda)\equiv Q_{s,p}(t)^2-
 \frac{c' p^2\lambda^{p-1}}{t(1-t)Q_{s,p}'(t)^2}
 \pmod{p^3\mathcal O}.
\]
For $\lambda\in\Zp^\times$, the factor $\lambda^{p-1}$ is $1$
modulo $p$, including when $t$ lies in an unramified quadratic extension.
\end{remark}

\subsection{Weighted sums and changes of variable}
\label{sec:weighted-transport}

Equation~\eqref{eq:moment-product} gives the following weighted form.

\begin{corollary}\label{thm:lift}
Let $s,\lambda\in\Zp$, assume
$\lambda(1-\lambda)\in\Zp^\times$ and
$F_{s,p}(\lambda)\equiv0\pmod p$, and put
$M_j=(\theta^jF_{s,p})(\lambda)$. If $A\in\Zp^\times$ and
$B,\rho\in\Zp$ satisfy
\begin{equation}\label{eq:weighted}
 AM_1+BM_0\equiv\rho p\pmod{p^2},
\end{equation}
then
\begin{equation}\label{eq:masterlift}
 M_0M_2\equiv\frac{p^2}{2}
 \left(\frac{\rho^2}{A^2}
       -\frac{c'\lambda}{1-\lambda}\right)
 \pmod{p^3}.
\end{equation}
Since $M_2$ is a unit, only $M_2\bmod p$ is needed to determine
$M_0\bmod p^3$. The formula allows $\rho\equiv0\pmod p$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:doublezeros}, $M_0\in p^2\Zp$ and
$M_2\in\Zp^\times$. Hence \eqref{eq:weighted} implies
$M_1\equiv\rho p/A\pmod{p^2}$. Substitution in
\eqref{eq:moment-product} proves \eqref{eq:masterlift}.
\end{proof}

\begin{corollary}\label{cor:correctedsquare}
Under the hypotheses of Theorem~\ref{thm:defect}, suppose also that
$A,B,\rho\in\Zp$, that $A\rho$ is a unit, and that
\eqref{eq:weighted} holds. Then
\begin{align}
 Q_{s,p}(t)&\equiv
 \frac{\rho p(1-2t)}{2A\,t(1-t)Q_{s,p}'(t)}
 \pmod{p^2\mathcal O},\label{eq:ranktwo}\\
 F_{s,p}(\lambda)&\equiv
 \left(1-\frac{c'\lambda A^2}{(1-\lambda)\rho^2}\right)
 Q_{s,p}(t)^2\pmod{p^3\mathcal O}.
 \label{eq:correctedsquare}
\end{align}
\end{corollary}
\begin{proof}
Congruences \eqref{eq:weighted} and \eqref{eq:clausen-jets} give
$2A\,t(1-t)QQ'/(1-2t)\equiv\rho p\pmod{p^2}$, proving
\eqref{eq:ranktwo}.
Its square expresses $p^2$ modulo $p^3$ in terms of $Q^2$;
substitution into \eqref{eq:defect} proves
\eqref{eq:correctedsquare}.
\end{proof}

The following comparison requires the identity modulo $p$ to hold
as an identity of rational functions.

\begin{proposition}\label{thm:transport}
Let $\mathcal O/\Zp$ be finite unramified, with residue field $k$.
For $i=1,2$, let $F_i=F_{s_i,p}$ with $s_i,\lambda_i\in\Zp$,
$\lambda_i(1-\lambda_i)$ a unit, and $F_i(\lambda_i)\equiv0\pmod p$.
Suppose that in $k(u)$ one has
\[
 \overline F_1(\phi(u))=g(u)\overline F_2(\psi(u)),
\]
where $\phi,\psi,g$ are regular at $u_0\in k$ and satisfy
\[
 \phi(u_0)=\bar\lambda_1,\qquad \psi(u_0)=\bar\lambda_2,\qquad
 g(u_0)\phi'(u_0)\psi'(u_0)\ne0.
\]
Put
\[
 \mu=g(u_0)\frac{\bar\lambda_1^2\psi'(u_0)^2}
                       {\bar\lambda_2^2\phi'(u_0)^2}
 \in k^\times.
\]
Writing $M_{2,i}=(\theta^2F_i)(\lambda_i)$, one has
$\overline M_{2,1}=\mu\overline M_{2,2}$. If, in addition,
\[
 F_i(\lambda_i)M_{2,i}\equiv\kappa_i p^2\pmod{p^3\mathcal O}
 \qquad(i=1,2)
\]
for $\kappa_i\in\mathcal O$, then any integral lift of $\mu$ satisfies
\begin{equation}\label{eq:transport-comparison}
 \mu\kappa_2F_1(\lambda_1)
 \equiv\kappa_1F_2(\lambda_2)\pmod{p^3\mathcal O}.
\end{equation}
Neither $\kappa_1$ nor $\kappa_2$ is required to be a unit.
\end{proposition}
\begin{proof}
Differentiate the rational-function identity twice at $u_0$.
The values and first derivatives of the $\overline F_i$ vanish by
Proposition~\ref{prop:doublezeros}, leaving
\[
 \overline F_1''(\bar\lambda_1)\phi'(u_0)^2
 =g(u_0)\overline F_2''(\bar\lambda_2)\psi'(u_0)^2.
\]
Since $\overline M_{2,i}=\bar\lambda_i^2
\overline F_i''(\bar\lambda_i)$, this proves the derivative relation.
The $M_{2,i}$ are units and the values $F_i(\lambda_i)$ lie in
$p^2\mathcal O$. Thus
$F_i(\lambda_i)/p^2\equiv\kappa_i/M_{2,i}\pmod p$;
substitution of the derivative relation proves
\eqref{eq:transport-comparison}.
\end{proof}

\subsection{Finite transformations}

The following identities transfer the second moment at a double zero.
They hold as polynomial identities, so they may be differentiated before
the parameter is specialized.

\begin{lemma}\label{lem:finite-transformations}
Let $p>3$ and $m=(p-1)/2$. Reduction modulo $p$ gives
\begin{align}
 \overline F_{1/2,p}(z)
 &=(-1)^m z^m\overline F_{1/2,p}(z^{-1}),
 \label{C49:reciprocal}\\
 \overline F_{1/2,p}(z)
 &=(1-z)^m\overline F_{1/4,p}
 \left(-\frac{4z}{(1-z)^2}\right),
 \label{C419:quadratic}\\
 \overline F_{1/2,p}(z)
 &=(1-z/4)^m\overline F_{1/6,p}
 \left(\frac{27z^2}{(4-z)^3}\right).
 \label{L7:cubic}
\end{align}
The right sides are polynomials of degree at most $m$.
Identity~\eqref{C49:reciprocal} also holds for $p=3$.
\end{lemma}
\begin{proof}
Since $(1/2)_k/k!\equiv(-1)^k\binom mk\pmod p$ for $0\le k<p$,
coefficient reversal in
$\overline F_{1/2,p}(z)=\sum_{k=0}^m(-1)^k\binom mk^3z^k$
proves \eqref{C49:reciprocal}.

For $d=4,6$, direct differentiation gives
\[
 L_{1/2}\{a^{-1/2}g(w)\}=a^{-1/2}q\,(L_{1/d}g)(w),
\]
where the operator on the right acts in $w$. The functions are given
by the two rows of the table
\[
 \begin{array}{c|cccc}
 d&a&w&\theta\log w&q\\ \hline
 4&1-z&-4z/(1-z)^2&(1+z)/(1-z)&1+z\\[2pt]
 6&1-z/4&27z^2/(4-z)^3&(z+8)/(4-z)&z+8.
 \end{array}
\]
The formal solutions of $L_{1/d}g=0$ with constant term $1$ are
unique by their coefficient recurrences. Hence the displayed identity
proves the corresponding series transformations in characteristic zero. Reduce their coefficients
through degree $m$ modulo $p$, replacing $a^{-1/2}$ by $a^m$.
The signature-four coefficients vanish for
$\lfloor p/4\rfloor<k<p$, and the retained terms are multiples of
$z^ka^{m-2k}$. The signature-six coefficients vanish for
$\lfloor p/6\rfloor<k<p$, and their retained terms are multiples of
$z^{2k}a^{m-3k}$. All these terms are polynomials of degree at most
$m$, since $m-2\lfloor p/4\rfloor\in\{0,1\}$ and
$m-3\lfloor p/6\rfloor\in\{0,2\}$.
Equality through degree $m$ therefore proves
\eqref{C419:quadratic} and \eqref{L7:cubic}.
\end{proof}

\section{Local fields and separation of roots}
\label{sec:local-splitting}

Throughout this section put $F=F_{s,p}$, $\theta=z\,d/dz$,
and $c=s(1-s)$,
with $s\in\Zp$ and $c'$ as in \eqref{eq:shifted-parameter}.
Proposition~\ref{prop:doublezeros} shows that every zero of
$\overline F$ away from $0$ and $1$ is double. Evaluating
\eqref{eq:Jexact} at the nearby critical point determines the fields
generated by the roots above that zero.

\subsection{The fields above a double zero}

\begin{theorem}[Local splitting]\label{thm:complete-local-splitting}
Let $K_0/\Q_p$ be a finite unramified extension, with ring of
integers $\mathcal O_0$ and residue field $k_0$. Let $s\in\Zp$ and
$\lambda_0\in\mathcal O_0$, assume that
$\lambda_0(1-\lambda_0)\in\mathcal O_0^\times$ and
$F_{s,p}(\lambda_0)\in p\mathcal O_0$, and put $F=F_{s,p}$.
There is a unique $\tau\in\lambda_0+p\mathcal O_0$ such that
$F'(\tau)=0$.

If $c'\ne0$, put $m=\vp(c')$. The residue disc
\[
 \{z\in\overline{\Q}_p:\vp(z-\lambda_0)>0\}
\]
contains exactly two roots $\alpha,\beta$ of $F$. They are simple,
both satisfy $\vp(\alpha-\lambda_0),\vp(\beta-\lambda_0)\ge1$, and
\begin{equation}\label{eq:exact-root-separation}
 \vp(\alpha-\beta)=\vp(F'(\alpha))=\vp(F'(\beta))
 =1+\frac m2.
\end{equation}
Their fields are
\begin{equation}\label{eq:exact-root-field}
 K_0(\alpha)=K_0(\beta)
 =K_0\!\left(\sqrt{c'\lambda_0(1-\lambda_0)}\right).
\end{equation}
Write $c'=p^m u$ with $u\in\Zp^\times$.
If $m$ is odd, the field in \eqref{eq:exact-root-field} is ramified
quadratic over $K_0$. If $m$ is even, both roots lie in $K_0$ precisely
when $\overline{u\lambda_0(1-\lambda_0)}$ is a square in
$k_0^\times$; otherwise they are conjugate over $K_0$ and belong to its unramified
quadratic extension.

If $c'=0$, the only root in this disc is
$\tau\in K_0$, and its multiplicity is exactly two.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:doublezeros},
$F'(\lambda_0)\in p\mathcal O_0$ and
$F''(\lambda_0)\in\mathcal O_0^\times$.
Hensel's lemma applied to $F'$ gives the stated critical point $\tau$.
Put
\[
 A=\frac12F''(\tau)\in\mathcal O_0^\times,\qquad
 f_0=F(\tau)\in p^2\mathcal O_0,
 \qquad
 T(z)=1+p\sum_{k=1}^{p-1}\frac{a_k(s)}{p+k}z^k.
\]
Here $T\in1+p\Zp[z]$. The exact identities
\eqref{eq:Jexact} and \eqref{eq:exact-shifted-coefficient} give
\[
 J_s[F](z)=-p^2c' U_s z^pT(z).
\]
At $z=\tau$ one has $\theta F=0$ and $\theta^2F=2A\tau^2$.
Consequently, after division by the unit $\tau$,
\begin{equation}\label{eq:critical-value-exact}
 f_0\{4A\tau(1-\tau)-cf_0\}
 =-p^2c' U_s\tau^{p-1}T(\tau).
\end{equation}
The expression in braces is a unit.

Define $d=-f_0/A$. If $c'\ne0$, equation
\eqref{eq:critical-value-exact} yields
\begin{equation}\label{eq:critical-squareclass}
 d=\frac{p^2c'\tau^{p-2}}{4A^2(1-\tau)}
 \frac{U_sT(\tau)}{1-cf_0/(4A\tau(1-\tau))}.
\end{equation}
The second factor belongs to $1+p\mathcal O_0$, so $\vp(d)=2+m$.
Every element of $1+p\mathcal O_0$ is a square because $p$ is odd.
Moreover,
\[
 \frac{\tau^{p-2}}{1-\tau}
 =\tau(1-\tau)
     \left(\frac{\tau^{(p-3)/2}}{1-\tau}\right)^2,
 \qquad
 \frac{\tau(1-\tau)}{\lambda_0(1-\lambda_0)}\in1+p\mathcal O_0.
\]
Thus $d$ and $c'\lambda_0(1-\lambda_0)$ have the same
square class in $K_0^\times$. If $c'=0$,
\eqref{eq:critical-value-exact} instead gives $f_0=d=0$.

An integral change of variable reduces the local equation to a quadratic.
Taylor expansion in $\mathcal O_0[Y]$ gives
\[
 F(\tau+Y)=f_0+AY^2\{1+YK(Y)\},\qquad K\in\mathcal O_0[Y].
\]
The series
\[
 h(Y)=Y\sqrt{1+YK(Y)}=Y+O(Y^2)
\]
has coefficients in $\mathcal O_0$, and so does its compositional inverse.
Both series converge whenever $\vp(Y)>0$ and define mutually inverse
maps on the maximal ideal of every finite extension of $K_0$.
They preserve distances: if $\vp(Y_1),\vp(Y_2)>0$, then
\[
 \vp\bigl(h(Y_1)-h(Y_2)\bigr)=\vp(Y_1-Y_2),
 \qquad \vp(h'(Y_1))=0.
\]
Indeed, after division by $Y_1-Y_2$, the first difference is a unit
congruent to $1$ in the residue field. In this coordinate,
\begin{equation}\label{eq:local-morse-form}
 F(\tau+Y)=A\{h(Y)^2-d\}.
\end{equation}

When $d\ne0$, the two roots are
$\tau+h^{-1}(\sqrt d)$ and $\tau+h^{-1}(-\sqrt d)$.
They lie in $K_0(\sqrt d)$, while evaluation of $h$ at either root
shows that its field of definition contains $\sqrt d$.
The square class computation proves \eqref{eq:exact-root-field}.
Since $\vp(\sqrt d)=1+m/2$, the isometry gives the claimed location
and separation. Differentiation of \eqref{eq:local-morse-form} gives
\[
 F'(\tau+Y)=2A h(Y)h'(Y),
\]
which proves the derivative valuation and simplicity. The splitting
and ramification assertions follow from the classification of
quadratic extensions of $K_0$ in odd residue characteristic.
Finally, if $d=0$, equation \eqref{eq:local-morse-form} has exactly
one root in the residue disc, namely $Y=0$, and its
multiplicity is two.
\end{proof}

\subsection{Integral roots and examples}

\begin{corollary}[Integral roots]\label{cor:integral-roots}
Let $s\in\Zp$, assume $c'\ne0$, and put
\[
 r=\langle-s\rangle_p,\qquad n=\min\{r,p-1-r\},
 \qquad m=\vp(c').
\]
The polynomial $F_{s,p}$ has exactly $n$ roots in
$\overline{\Q}_p$ of nonnegative valuation, and all these roots are
simple. Let $L$ be the field generated over $\Q_p$ by these roots,
with $L=\Q_p$ if there are none. Then
\[
 e(L/\Q_p)\le2.
\]
Equality holds precisely when $m$ is odd and $n\ge2$; otherwise
$L/\Q_p$ is unramified.
\end{corollary}
\begin{proof}
Reduction of the coefficients gives
$\overline Q_{s,p}(t)=P_n(1-2t)$, where $P_n$ is the Legendre
polynomial. Indeed, the two upper parameters reduce, in either order,
to $-n,n+1$, and the series terminates at $n$ modulo $p$.
Lemma~\ref{lem:finiteclausen} therefore gives
\[
 \overline F_{s,p}(1-x^2)=P_n(x)^2.
\]
Since $n\le(p-1)/2$, $P_n$ has degree $n$ in characteristic $p$.
Its differential equation
\[
 (1-x^2)P_n''-2xP_n'+n(n+1)P_n=0
\]
excludes a root of multiplicity $2\le j<p$ away from $x=\pm1$;
these two points are not roots because $P_n(1)=1$ and
$P_n(-1)=(-1)^n$. Thus all its roots are simple.
By parity, write $P_n(x)=x^\varepsilon H(x^2)$ with
$\varepsilon\in\{0,1\}$ and $\varepsilon\equiv n\pmod2$.
The simplicity just established gives $H(0)\ne0$. Consequently,
\[
 \overline F_{s,p}(z)=(1-z)^\varepsilon H(1-z)^2,
 \qquad \deg H=\lfloor n/2\rfloor,
\]
where $H$ is separable and $H(0)H(1)\ne0$.

Each root of $H(1-z)$ gives exactly two simple roots of $F_{s,p}$ by
Theorem~\ref{thm:complete-local-splitting}, applied over a finite unramified
extension containing that residue root. When $\varepsilon=1$, the
simple residual root $z=1$ lifts uniquely to a simple root in $\Q_p$.
Every integral root must reduce to one of these residual roots, so
there are exactly $2\lfloor n/2\rfloor+\varepsilon=n$.

Choose a finite unramified extension $E/\Q_p$ whose residue field
contains all the roots of $H(1-z)$ and in which the unit factors
in \eqref{eq:exact-root-field} are squares.
If $m$ is even, every integral root lies in $E$; if $m$ is odd, every
one lies in $E(\sqrt p)$. Hence $e(L/\Q_p)\le2$, and $L$ is
unramified when $m$ is even. If $n\le1$, the reduction has no double
roots and $L=\Q_p$. Finally, when $m$ is odd and
$n\ge2$, one pair of roots has difference of valuation $1+m/2$,
which is not an integer. Since both roots belong to $L$, this forces
$L$ to be ramified, and its ramification index is therefore two.
\end{proof}

\begin{example}[Split, ramified, and coincident roots]
\label{ex:ramified-splitting}\label{ex:elementary-splitting}
Let $p>3$ and $s=-2+p\delta$ with $\delta\in\Zp$. Then
\[
 \overline F_{s,p}(z)=(1-\tfrac32z)^2,
 \qquad c'=\delta(1-\delta).
\]
For $\delta\ne0,1$, the two roots above $2/3$ therefore
have field of definition
\[
 \Q_p\!\left(\sqrt{2\delta(1-\delta)}\right),
\]
and their separation has valuation
$1+\tfrac12\vp(\delta(1-\delta))$.
For $\delta=1/2$, both roots lie in $\Q_p$ precisely when
$p\equiv1,7\pmod8$. For $\delta=p$, equivalently $s=-2+p^2$, this is the ramified
quadratic field $\Q_p(\sqrt{2p})$ and the separation has valuation
$3/2$. More generally, when $\delta=p^e$ with $e\ge1$, the valuation
of the difference of the roots is $1+e/2$, and their field is ramified
precisely when $e$ is odd. At $\delta=0$,
\[
 F_{-2,p}(z)=(1-\tfrac32z)^2,
\]
so the two roots coincide at $2/3$.
\end{example}

\subsection{The next digits of the roots}

Fix $\lambda_0\in\Zp$ satisfying the hypotheses of
Proposition~\ref{prop:doublezeros}. To study roots in
$\lambda_0+p\Zp$, put
\[
 G_{\lambda_0}(X)=p^{-2}F(\lambda_0+pX).
\]

\begin{theorem}[Lifting modulo $p^3$]\label{thm:quadratic-lift}
Assume that $\lambda_0(1-\lambda_0)\in\Zp^\times$ and
$F(\lambda_0)\equiv0\pmod p$. Then
$G_{\lambda_0}\in\Zp[X]$ and
\begin{equation}\label{eq:local-quadratic}
 \begin{gathered}
 \overline G_{\lambda_0}(X)=AX^2+BX+C,\\
 A=\overline{F''(\lambda_0)/2},\quad
 B=\overline{F'(\lambda_0)/p},\quad
 C=\overline{F(\lambda_0)/p^2}.
 \end{gathered}
\end{equation}
Here $A\ne0$, and in $\Fp$ one has
\begin{equation}\label{eq:local-discriminant}
 B^2-4AC=\frac{c'}{\lambda_0(1-\lambda_0)}.
\end{equation}
Consequently the number of classes $\lambda\bmod p^2$ with
$\lambda\equiv\lambda_0\pmod p$ and
$F(\lambda)\equiv0\pmod{p^3}$ is
\begin{equation}\label{eq:local-lift-count}
 1+\leg{c'\lambda_0(1-\lambda_0)}{p}.
\end{equation}
The Legendre symbol in \eqref{eq:local-lift-count} is defined to be
zero when its numerator is zero modulo $p$.
\end{theorem}
\begin{proof}
Expand $F(\lambda_0+Y)$ as a polynomial in $Y$ with integral
coefficients. Its constant coefficient belongs to $p^2\Zp$ and its
linear coefficient to $p\Zp$, by Proposition~\ref{prop:doublezeros}.
Substituting $Y=pX$ proves the integrality and reduction in
\eqref{eq:local-quadratic}; the same proposition gives $A\ne0$.

Divide \eqref{eq:Jcong} at $\lambda_0$ by $p^2$ and reduce modulo
$p$. The products $F\theta F$ and $F^2$ disappear, while
\[
 (\theta F)(\lambda_0)=\lambda_0F'(\lambda_0),\qquad
 (\theta^2F)(\lambda_0)\equiv\lambda_0^2F''(\lambda_0)\pmod p.
\]
Using $\lambda_0^p\equiv\lambda_0\pmod p$, we obtain
\[
 (1-\lambda_0)\lambda_0^2(4AC-B^2)
 =-c'\lambda_0
 \quad\text{in }\Fp.
\]
This proves \eqref{eq:local-discriminant}. Since $F'(\lambda)\equiv0
\pmod p$ throughout the residue class, $F(\lambda)\bmod p^3$ is
independent of the representative chosen for $\lambda\bmod p^2$.
The classes in question
are parametrized by $X\in\Fp$ and are precisely the roots of
$AX^2+BX+C$. A quadratic with nonzero leading coefficient has
$1+\leg{B^2-4AC}{p}$ roots. Multiplication of its discriminant by
the square $\lambda_0^2(1-\lambda_0)^2$ gives
\eqref{eq:local-lift-count}.
\end{proof}

Changing the chosen lift $\lambda_0$ translates the quadratic in
\eqref{eq:local-quadratic}. Its discriminant, and hence the count,
depends only on the residue class of $\lambda_0$ and on
$c'\bmod p$.

\begin{corollary}[Splitting in the residue disc]\label{cor:padic-splitting}
Under the hypotheses of Theorem~\ref{thm:quadratic-lift}, assume
$c'\in\Zp^\times$, and let $K/\mathbb Q_p$ be the unramified
quadratic extension with ring of integers $\mathcal O_K$.
The polynomial $F$ has exactly two zeros $\alpha,\beta$ in
$\lambda_0+p\mathcal O_K$. They are simple, and
\[
 v_p(\alpha-\beta)=1,\qquad
 v_p(F'(\alpha))=v_p(F'(\beta))=1.
\]
Both belong to $\mathbb Q_p$ if
$\leg{c'\lambda_0(1-\lambda_0)}{p}=1$; otherwise they are
conjugate over $\mathbb Q_p$ and neither belongs to $\mathbb Q_p$.
Exactly two classes $\lambda\bmod p^2$ in $\lambda_0+p\mathcal O_K$
satisfy $F(\lambda)\equiv0\pmod{p^3}$. For every $n\ge1$, each of
these classes lifts uniquely to a class modulo $p^{n+1}$ satisfying
$F(\lambda)\equiv0\pmod{p^{n+2}}$.
\end{corollary}
\begin{proof}
The exact fields and valuations follow from
Theorem~\ref{thm:complete-local-splitting}. Since
$F(\lambda_0+pX)=p^2G_{\lambda_0}(X)$, the congruence modulo $p^2$
holds throughout this disc. The reduction of $G_{\lambda_0}$ is a
separable quadratic over $\Fp$, so it has two distinct roots in
the residue field of $K$. Hensel's lemma lifts each root uniquely
modulo $p^n$. Substituting $\lambda=\lambda_0+pX$ gives the
asserted classes modulo $p^{n+1}$.
\end{proof}

\section{Prime-power truncations and ramification}
\label{sec:prime-power}

The identity \eqref{eq:Jderivative} applies at truncation length $p^e$.
The resulting boundary term and the multiplicities modulo $p$ give the
derivative valuations and ramification bounds below. Iterated parameter
shifts occur in Dwork's theory \cite[Section~2]{Dwork1973}; here we use
integral binomial coefficients and the finite invariant.

For $u\in\Zp$, put $u^\dagger=(u+\langle-u\rangle_p)/p$.
Thus $s^\dagger=s'$ in \eqref{eq:shifted-parameter}. Define
\[
 s_0=s,\qquad s_{j+1}=s_j^\dagger\quad(j\ge0),\qquad
 F_e=F_{s,p^e},\quad c_e=s_e(1-s_e)\quad(e\ge1).
\]

\begin{lemma}[Boundary term and factorization modulo $p$]
\label{lem:prime-power-boundary}
There is $U_e\in1+p\Zp$ such that
\begin{equation}\label{eq:prime-power-boundary}
 2a_{p^e}(s)=c_eU_e,\qquad
 J_s[F_e](z)=-p^{2e}c_eU_e z^{p^e}T_e(z),
\end{equation}
where
\begin{equation}\label{eq:prime-power-filtration}
 \begin{split}
 T_e(z)
 &=\sum_{k=0}^{p^e-1}\frac{p^e a_k(s)}{p^e+k}z^k\\
 &=1+\sum_{j=1}^e p^j
   \sum_{\substack{1\le \ell<p^j\\p\nmid\ell}}
   \frac{a_{p^{e-j}\ell}(s)}{p^j+\ell}
       z^{p^{e-j}\ell}
 \in1+p\Zp[z].
 \end{split}
\end{equation}
Moreover,
\begin{equation}\label{eq:prime-power-Lucas}
 \overline F_e(z)
 =\prod_{j=0}^{e-1}
       \overline F_{s_j,p}(z)^{p^j}.
\end{equation}
In particular, if
\[
 n_j=\min\{\langle-s_j\rangle_p,p-1-\langle-s_j\rangle_p\},
\]
then $\deg\overline F_e=\sum_{j=0}^{e-1}p^j n_j$.
\end{lemma}
\begin{proof}
For $u\in\Zp$, separate the factors divisible by $p$ in
$(u)_{p^e}$ and in $(p^e)!$. This gives
\[
 \frac{(u)_{p^e}}{(p^e)!}
 =\frac{(u^\dagger)_{p^{e-1}}}{(p^{e-1})!}
 \frac{\displaystyle\prod_{\substack{0\le i<p^e\\
                    i\not\equiv\langle-u\rangle_p\ (p)}}(u+i)}
      {\displaystyle\prod_{\substack{1\le i\le p^e\\p\nmid i}}i}.
\]
The quotient of products belongs to $1+p\Zp$: the numerator and
denominator contain each nonzero residue modulo $p$ the same number
of times.
Iteration, together with $(1/2)^\dagger=1/2$ and
$(1-s_j)^\dagger=1-s_{j+1}$, proves the first identity in
\eqref{eq:prime-power-boundary}, including when $c_e=0$.

The coefficient recurrence and \eqref{eq:Jderivative} give
\[
 L_sF_e=-p^{3e}a_{p^e}(s)z^{p^e},\qquad
 J_s[F_e]=-2p^{3e}a_{p^e}(s)
       \sum_{k=0}^{p^e-1}\frac{a_k(s)}{p^e+k}z^{p^e+k}.
\]
This proves the remaining identity in
\eqref{eq:prime-power-boundary}. For $0<k<p^e$, write
$k=p^{e-j}\ell$ with $p\nmid\ell$ to obtain
\eqref{eq:prime-power-filtration}.

The Lucas congruence follows from
$-u=\langle-u\rangle_p-pu^\dagger$ and
\[
 (1+X)^{-u}\equiv
 (1+X)^{\langle-u\rangle_p}(1+X^p)^{-u^\dagger}
 \pmod p.
\]
Comparing coefficients and using that $p$ is odd yields
\[
 a_{pn+r}(s)\equiv a_r(s)a_n(s')\pmod p
 \qquad(0\le r<p).
\]
Iterating proves \eqref{eq:prime-power-Lucas}. The degree of
$\overline F_{s_j,p}$ is $n_j$: its coefficients are units through
degree $n_j$, and vanish modulo $p$ thereafter. The degree assertion
follows.
\end{proof}

\begin{theorem}[Integral roots at higher truncation]
\label{thm:prime-power-roots}
Assume $c_e\ne0$ and put $m_e=\vp(c_e)$. The polynomial $F_e$
has exactly
\[
 \sum_{j=0}^{e-1}p^j n_j
\]
integral roots in $\overline{\Q}_p$, all simple. Every such root
$\alpha$ with $\bar\alpha\ne1$ satisfies
\begin{equation}\label{eq:prime-power-derivative}
 \vp(F_e'(\alpha))=e+\frac{m_e}{2}.
\end{equation}

Let $\bar\lambda\ne0,1$ be a root of $\overline F_e$, and put
\begin{equation}\label{eq:prime-power-multiplicity}
 M
 =2\sum_{\substack{0\le j<e\\
          \overline F_{s_j,p}(\bar\lambda)=0}}p^j.
\end{equation}
There are exactly $M$ roots above $\bar\lambda$.
Over a finite unramified field whose residue field contains $\bar\lambda$, let
$W$ be the monic polynomial with precisely these
roots. Then
\begin{equation}\label{eq:prime-power-discriminant}
 \vp\!\left(\operatorname{disc}W\right)
 =M\left(e+\frac{m_e}{2}\right).
\end{equation}
If a finite extension $L/\Q_p$ contains all these roots, then
\begin{equation}\label{eq:prime-power-ramification-bound}
 e(L/\Q_p)\ge
 \frac{M-1}{e+m_e/2}.
\end{equation}
\end{theorem}
\begin{proof}
Since $F_e(0)=1$ and its coefficients are integral, no root has
positive valuation. Write $F_e(z)=\prod_\alpha(1-z/\alpha)$
over a splitting field, initially with multiplicities. Each root
of negative valuation contributes the constant polynomial $1$
after reduction; each root of valuation zero contributes a linear
factor. It follows that exactly $\deg\overline F_e$ roots, counted
with multiplicity, are integral. Lemma~\ref{lem:prime-power-boundary}
gives the asserted count.

At any integral root $\alpha$, equation
\eqref{eq:prime-power-boundary} becomes
\begin{equation}\label{eq:prime-power-root-identity}
 (1-\alpha)\alpha^2F_e'(\alpha)^2
 =p^{2e}c_eU_e\alpha^{p^e}T_e(\alpha).
\end{equation}
Its right-hand side is nonzero, because $\alpha$ is a unit and
$T_e(\alpha)\in1+p\mathcal O_{\Q_p(\alpha)}$. In particular,
$\alpha\ne1$ and $F_e'(\alpha)\ne0$. This proves simplicity,
including for the roots reducing to $1$. If
$\bar\alpha\ne1$, taking valuations proves
\eqref{eq:prime-power-derivative}.

By Proposition~\ref{prop:doublezeros}, every root of
$\overline F_{s_j,p}$ other than $0$ and $1$ is double. Equation
\eqref{eq:prime-power-Lucas} therefore gives
\eqref{eq:prime-power-multiplicity} and the number of roots above
$\bar\lambda$. These roots are preserved by the Galois group over any
finite unramified field whose residue field contains $\bar\lambda$.
Thus $W$ has coefficients in that field's ring of
integers. At each of its roots, the quotient $F_e/W$
has unit value:
the other integral roots have different residues, and the
nonintegral roots contribute units to $\prod_\alpha(1-z/\alpha)$.
Passing from the corresponding factors in this product to the monic
polynomial $W$ multiplies them by a unit, since its
roots are units.
Consequently
\[
 \vp\bigl(W'(\alpha)\bigr)
 =\vp(F_e'(\alpha))=e+m_e/2.
\]
Taking the product over the roots of $W$ proves
\eqref{eq:prime-power-discriminant}.

Finally, differences of distinct roots above $\bar\lambda$ have
valuation at least $1/e(L/\Q_p)$. Hence, at each such root,
\[
 e+m_e/2
 =\sum_{\substack{\beta\ne\alpha\\
             \bar\beta=\bar\lambda}}
          \vp(\alpha-\beta)
 \ge\frac{M-1}{e(L/\Q_p)},
\]
which proves \eqref{eq:prime-power-ramification-bound}.
\end{proof}

\begin{corollary}[Residual double zeros at higher truncation]
\label{cor:prime-power-double}
Let $K_0/\Q_p$ be finite unramified with ring of integers
$\mathcal O_0$, and let
$\lambda_0\in\mathcal O_0$ satisfy
$\lambda_0(1-\lambda_0)\in\mathcal O_0^\times$ and
\[
 \overline F_{s_0,p}(\bar\lambda_0)=0,
 \qquad
 \overline F_{s_j,p}(\bar\lambda_0)\ne0
 \quad(1\le j<e).
\]
If $c_e\ne0$, the two roots $\alpha,\beta$ of $F_e$ above
$\bar\lambda_0$ satisfy
\begin{equation}\label{eq:prime-power-quadratic-field}
 K_0(\alpha)=K_0(\beta)
 =K_0\!\left(\sqrt{c_e\lambda_0(1-\lambda_0)}\right),
 \qquad
 \vp(\alpha-\beta)=e+\frac12\vp(c_e).
\end{equation}
If $c_e=0$, this disc instead contains one root in $K_0$,
of multiplicity two.
\end{corollary}
\begin{proof}
The factorization \eqref{eq:prime-power-Lucas} and
Proposition~\ref{prop:doublezeros} show that the stated conditions make
the residual multiplicity exactly two, whether or not $c_e$ vanishes.
Thus $F_e''(\lambda_0)$ is a unit and $F_e'$ has a unique
zero $\tau\in\lambda_0+p\mathcal O_0$. Put
$A=F_e''(\tau)/2$ and $f_0=F_e(\tau)$. The exact identity
at this critical point is
\[
 f_0\{4A\tau(1-\tau)-cf_0\}
 =-p^{2e}c_eU_e\tau^{p^e-1}T_e(\tau).
\]
Here $f_0\in p\mathcal O_0$, and the expression in braces is
a unit. If $c_e\ne0$, it follows that $d=-f_0/A$ has valuation
$2e+\vp(c_e)$ and square class
$c_e\lambda_0(1-\lambda_0)$. Indeed, up to a principal unit,
\[
 d=\frac{p^{2e}c_e\tau^{p^e-2}}{4A^2(1-\tau)},
 \qquad
 \frac{\tau^{p^e-2}}{1-\tau}
 =\tau(1-\tau)
   \left(\frac{\tau^{(p^e-3)/2}}{1-\tau}\right)^2.
\]
The integral change of coordinate in the proof of
Theorem~\ref{thm:complete-local-splitting} gives
$F_e(\tau+Y)=A\{h(Y)^2-d\}$ on the residue disc of $\lambda_0$.
Since $h$ is an isometry with an integral inverse, this proves
\eqref{eq:prime-power-quadratic-field}. If $c_e=0$, the same
identity gives $f_0=d=0$, and hence one double root $\tau$.
\end{proof}

\begin{example}\label{ex:prime-power-isolated-double}
Let $p>3$ and $s=-2+p^e\gamma$ with $\gamma\in\Zp$.
Then $s_j=p^{e-j}\gamma$ for $1\le j\le e$, and
\[
 \overline F_{s_0,p}(z)=(1-3z/2)^2,
 \qquad \overline F_{s_j,p}(z)=1\quad(1\le j<e).
\]
For $\gamma\ne0,1$, the two roots of $F_e$ above $2/3$ generate
$\Q_p(\sqrt{2\gamma(1-\gamma)})$, and the valuation of their
difference is $e+\vp(\gamma(1-\gamma))/2$.
For $\gamma=1/2$ their field is $\Q_p(\sqrt2)$ and their
difference has valuation $e$. For $\gamma=0$ they coincide at $2/3$.
\end{example}

\begin{corollary}[Unbounded ramification]
\label{cor:prime-power-unbounded}
Fix an odd prime $p$ and let $L_e$ be the field generated over
$\Q_p$ by all integral roots of $F_{1/2,p^e}$. Then
\begin{equation}\label{eq:prime-power-unbounded}
 e(L_e/\Q_p)\ge
 \begin{cases}
  (3^e-1)/(2e), & p=3,\\[2pt]
  \bigl(2(p^e-1)/(p-1)-1\bigr)/e, & p\ge5.
 \end{cases}
\end{equation}
In particular, $e(L_e/\Q_p)\to\infty$ as $e\to\infty$.
\end{corollary}
\begin{proof}
All shifted parameters equal $1/2$, so $c_e=1/4$ and $m_e=0$.
For $p\ge5$, the polynomial $\overline F_{1/2,p}$ has degree
$(p-1)/2\ge2$ and at least one double root different from $0$ and $1$,
by the factorization in the proof of Corollary~\ref{cor:integral-roots}.
By \eqref{eq:prime-power-Lucas}, each such residue has multiplicity
$2(1+p+\cdots+p^{e-1})$ in $\overline F_e$.
The claimed bound follows from \eqref{eq:prime-power-ramification-bound}.

For $p=3$, we have $\overline F_{1/2,3}=1-z$, so
\eqref{eq:prime-power-Lucas} gives
$\overline F_e=(1-z)^M$ with $M=(3^e-1)/2$.
By Theorem~\ref{thm:prime-power-roots}, the $M$ integral roots
are simple and all reduce to $1$. Put $R=e(L_e/\Q_3)$ and
normalize the valuation on $L_e$ by $w=R v_3$, so its value group
is $\mathbb Z$. Fix an integral root $\alpha$. By
\eqref{eq:prime-power-root-identity}, $\alpha\ne1$ and
\[
 eR=w(F_e'(\alpha))+\tfrac12 w(1-\alpha).
\]
The second term is positive and is an integer because both
$eR$ and $w(F_e'(\alpha))$ are integers. In the factorization
$F_e(z)=\prod_\beta(1-z/\beta)$ the factors from nonintegral
roots are units at $\alpha$. Since all integral roots are units
with the same residue,
\[
 w(F_e'(\alpha))=
 \sum_{\substack{\beta\ne\alpha\\ \beta\ \mathrm{integral}}}
 w(\alpha-\beta)\ge M-1.
\]
Thus $eR\ge M$, as required.
\end{proof}

For example, at $p=5$ and $e=2$ the bound is
$e(L_2/\Q_5)\ge11/2$, hence $e(L_2/\Q_5)\ge6$.
The integral roots therefore need not lie in a ramified quadratic
extension.

\begin{remark}\label{rem:prime-power-at-one}
For general $s$ with $c_e\ne0$, suppose that exactly $M>0$ roots
of $F_e$ reduce to $1$. Let $W_1$ be the monic polynomial whose
roots are precisely these $M$ roots. Then
\[
 \vp(\operatorname{disc} W_1)
 =M(e+m_e/2)-\tfrac12\vp(F_e(1)).
\]
Indeed, $F_e/W_1$ is a unit throughout the residue disc of $1$.
Hence $\vp(F'_e(\alpha))=\vp(W'_1(\alpha))$ at each of these roots
and $\sum_{\bar\alpha=1}\vp(1-\alpha)=\vp(F_e(1))$.
Taking valuations in \eqref{eq:prime-power-root-identity} and
summing over these roots proves the formula.
\end{remark}

\section{Three-term recurrences and ramified splitting}
\label{sec:three-term-splitting}

For a three-term recurrence, the truncation residual has two terms.
Their contributions to the invariant determine the local fields
and can cancel.
Throughout this section let $p>3$, let $a,b,c\in\Zp$, and suppose that
$u_0,\ldots,u_p\in\Zp$ satisfy
\begin{equation}\label{eq:rec-apery}
 u_0=1,\quad u_1=b,\qquad
 (n+1)^2u_{n+1}=\{an(n+1)+b\}u_n-cn^2u_{n-1}.
\end{equation}
The recurrence is required for $1\le n<p$; no integrality assumption
on the later coefficients is needed. Put
\[
 V_n=\binom{2n}{n}u_n,\qquad U(t)=\sum_{n=0}^{p-1}V_nt^n,
 \qquad D(t)=1-4at+16ct^2,
\]
\[
 \mathcal I[U]=D\{2U\theta^2U-(\theta U)^2\}
       +(\theta D)U\theta U+4t(-b+3ct)U^2,
 \qquad\theta=t\frac{d}{dt}.
\]
For integer parameters and integer sequences, Babanskyy
\cite[Section~2]{Babanskyy} proves the invariant identity and
automatic divisibility modulo $p^2$. Here we require only that the
parameters and the terms through $u_p$ be $p$-integral.

\begin{proposition}[The two boundary contributions]
\label{prop:rec-two-boundaries}
Set
\[
 w=\frac{V_{p-1}}p\in\Zp,\qquad
 B=4c(4p^2-1)w,
 \qquad \mathcal H_p(t)=\frac{\mathcal I[U](t)}{p^2}.
\]
Then $\mathcal H_p\in\Zp[t]$, and
\begin{equation}\label{eq:rec-H-exact}
\begin{split}
 \mathcal H_p(t)={}&-2V_pt^p
  \left(1+p\sum_{k=1}^{p-1}\frac{V_k}{p+k}t^k\right)\\
 &+2Bt^{p+1}\sum_{k=0}^{p-2}\frac{V_k}{p+1+k}t^k
   +Bw t^{2p}.
\end{split}
\end{equation}
In particular, define the polynomial
\[
 S_p(t)=\sum_{k=0}^{p-2}\frac{\overline V_k}{k+1}t^{k+1}
 \quad\text{in }\Fp[t].
\]
Its derivative is $\overline U$, since $p\mid V_{p-1}$, and
\begin{equation}\label{eq:rec-H-reduction}
 \overline{\mathcal H}_p(t)
 =-2\overline V_p t^p
  -8\overline c\,\overline w\,t^p S_p(t)
  -4\overline c\,\overline w^{\,2}t^{2p}.
\end{equation}
\end{proposition}
\begin{proof}
The recurrence gives
\[
 L=\theta^3-2t(2\theta+1)(a\theta^2+a\theta+b)
       +4ct^2(\theta+1)(2\theta+1)(2\theta+3),
\]
\begin{equation}\label{eq:rec-residual}
 LU=-p^3V_pt^p+p^2Bt^{p+1},
 \qquad\theta\mathcal I[U]=2U LU.
\end{equation}
These are the exact identities used in \cite[Section~2]{Babanskyy}.
Integrating coefficientwise and using $\mathcal I[U](0)=0$ gives
\[
 \mathcal I[U]
 =-2p^3V_p\sum_{k=0}^{p-1}\frac{V_k}{p+k}t^{p+k}
   +2p^2B\sum_{k=0}^{p-1}\frac{V_k}{p+1+k}t^{p+1+k}.
\]
The nonunit denominators are $p$ in the first sum and $2p$ in the
second. In the latter term $V_{p-1}=pw$. Separating these two terms
proves \eqref{eq:rec-H-exact}, including integrality, and reduction
modulo $p$ proves \eqref{eq:rec-H-reduction}.
\end{proof}

\begin{theorem}[Local fields and root separation]
\label{thm:rec-local-fields}
Let $K_0/\Q_p$ be finite unramified, with ring of integers
$\mathcal O_0$, let $\lambda_0\in\mathcal O_0$, and suppose
\[
 \lambda_0D(\lambda_0)\in\mathcal O_0^\times,
 \qquad U(\lambda_0)\in p\mathcal O_0.
\]
There is a unique $\tau\in\lambda_0+p\mathcal O_0$ such that
$U'(\tau)=0$. If $\mathcal H_p(\tau)\ne0$, put
$h=\vp(\mathcal H_p(\tau))$. There are exactly two roots
$\alpha,\beta$ of $U$ in the residue disc of $\lambda_0$.
They are simple and satisfy
\begin{equation}\label{eq:rec-field-separation}
\begin{gathered}
 K_0(\alpha)=K_0(\beta)
 =K_0\!\left(\sqrt{-D(\lambda_0)\mathcal H_p(\tau)}\right),\\
 \vp(\alpha-\beta)=\vp(U'(\alpha))=\vp(U'(\beta))
 =1+\frac h2.
\end{gathered}
\end{equation}
If $\mathcal H_p(\tau)=0$, the only root in that disc is $\tau$,
of multiplicity two.

The value at the critical point satisfies
\begin{equation}\label{eq:rec-critical-precision}
 \mathcal H_p(\tau)\equiv\mathcal H_p(\lambda_0)\pmod{p^3}.
\end{equation}
Consequently, if $\vp(\mathcal H_p(\lambda_0))\le2$, one may
replace $\mathcal H_p(\tau)$ by $\mathcal H_p(\lambda_0)$ in both
formulas \eqref{eq:rec-field-separation}. In particular,
$\vp(\mathcal H_p(\lambda_0))=1$ forces a ramified quadratic
extension, with $\vp(\alpha-\beta)=3/2$.
\end{theorem}
\begin{proof}
The reduction of $\mathcal I[U]$ is zero by
Proposition~\ref{prop:rec-two-boundaries}. At $\overline\lambda_0$
this forces $\overline U'=0$. The leading coefficient of $L$ in
ordinary derivatives is $t^3D(t)$, and $\deg\overline U<p$.
The multiplicity argument of Proposition~\ref{prop:doublezeros}
therefore gives a double zero and $U''(\lambda_0)$ a unit.
Reducing the invariant modulo $p^2$ then gives
$U(\lambda_0)\in p^2\mathcal O_0$. Hensel's lemma applied to $U'$
gives $\tau$.

Put $A=U''(\tau)/2$ and $f_0=U(\tau)$. At the critical point,
\begin{equation}\label{eq:rec-critical-identity}
 f_0\{4A\tau^2D(\tau)+4\tau(-b+3c\tau)f_0\}
 =p^2\mathcal H_p(\tau).
\end{equation}
The expression in braces is a unit. Thus, if the right side is nonzero,
$d=-f_0/A$ has valuation $2+h$ and square class
$-D(\lambda_0)\mathcal H_p(\tau)$. Indeed, after factoring out
$4A\tau^2D(\tau)$, the remaining factor lies in
$1+p^2\mathcal O_0$, and $D(\tau)/D(\lambda_0)\in1+p\mathcal O_0$.
Both factors are squares. The integral isometry used in
\eqref{eq:local-morse-form} reduces the local equation to $Y^2=d$.
Its coefficients and those of its inverse lie in $\mathcal O_0$,
and its derivative is a unit. It therefore gives the asserted fields,
derivative valuations, and separation; when $d=0$, it gives one double root.

For \eqref{eq:rec-critical-precision}, use
$\mathcal H_p=\mathcal I[U]/p^2$ and \eqref{eq:rec-residual}.
We have $U(\lambda_0)\in p^2\mathcal O_0$ and
$U'(\lambda_0)\in p\mathcal O_0$, while $LU$ and its derivative
have coefficients in $p^2\Zp$. Hence
\[
 \mathcal H_p'(\lambda_0)
 =\frac{2U(\lambda_0)(LU)(\lambda_0)}{p^2\lambda_0}
 \in p^2\mathcal O_0,
 \qquad \mathcal H_p''(\lambda_0)\in p\mathcal O_0,
\]
where the second bound follows by differentiating the first identity.
Expand $\mathcal H_p(\lambda_0+Y)$ by the binomial theorem.
All its coefficients belong to $\mathcal O_0$; the linear coefficient
belongs to $p^2\mathcal O_0$, and the quadratic coefficient
$\mathcal H_p''(\lambda_0)/2$ belongs to $p\mathcal O_0$ because
$2$ is a unit. Substituting $Y=\tau-\lambda_0\in p\mathcal O_0$
puts the linear and quadratic terms, and every term of degree at least
three, in $p^3\mathcal O_0$. This proves
\eqref{eq:rec-critical-precision}.
Finally, when the valuation of $\mathcal H_p(\lambda_0)$ is at most
two, the quotient $\mathcal H_p(\tau)/\mathcal H_p(\lambda_0)$
belongs to $1+p\mathcal O_0$, so their valuations and square classes
agree.
\end{proof}

For $\lambda_0\in\Zp$, the discriminant of
$p^{-2}U(\lambda_0+pX)\bmod p$ is
\begin{equation}\label{eq:rec-discriminant}
 -\frac{\overline{\mathcal H}_p(\overline\lambda_0)}
 {\overline\lambda_0^{\,2}\overline D(\overline\lambda_0)}.
\end{equation}
Equation \eqref{eq:rec-H-reduction} therefore determines this
discriminant. When it is nonzero, its square class determines
unramified splitting; when it vanishes, the next digit can force
ramification.

Under the hypotheses of Theorem~\ref{thm:rec-local-fields}, suppose
\[
 \vp(V_p)<\vp(cw),
\]
with $\vp(0)=+\infty$. The first term of \eqref{eq:rec-H-exact}
then has strictly smaller valuation than the other two. Hence
\begin{equation}\label{eq:rec-dominance}
 K_0(\alpha)=K_0(\beta)
 =K_0\!\left(\sqrt{2V_p\lambda_0D(\lambda_0)}\right),
 \qquad \vp(\alpha-\beta)=1+\frac12\vp(V_p).
\end{equation}
To determine the square class, note that the factor in parentheses in
the first term of \eqref{eq:rec-H-exact} is a principal unit, and $p$ is odd.
The case $c=0$ has only one boundary term, whereas
\eqref{eq:rec-dominance} also applies to nonzero $c$.

\begin{example}[Cancellation and ramification in an Ap\'ery recurrence]
\label{ex:apery-ramification}
Take $(a,b,c)=(11,3,-1)$ and $p=7$. These are the parameters of
Ap\'ery's recurrence for $\zeta(2)$; see \cite{ZagierApery}.
The sequence is $u_n=\sum_{k=0}^n\binom nk^2\binom{n+k}{k}$.
The recurrence gives
\[
 (u_0,\ldots,u_7)
 =(1,3,19,147,1251,11253,104959,1004307).
\]
One has
\[
 \overline U(t)=2(t-2)^2,\qquad D(2)=-151\equiv3\pmod7.
\]
At $t=2$, direct evaluation of the seven terms gives
\[
 (U,\theta U,\theta^2U)(2)
 \equiv(1225,1057,1962)\pmod{7^4}.
\]
Since $(\theta D)(2)=-216$ and $4t(-b+3ct)|_{t=2}=-72$,
substitution in the invariant yields
\[
 \mathcal I[U](2)\equiv1029=3\cdot7^3\pmod{7^4}.
\]
Theorem~\ref{thm:rec-local-fields} therefore gives exactly two roots
above $2$, with
\[
 \Q_7(\alpha)=\Q_7(\beta)=\Q_7(\sqrt{-7}),\qquad
 \vp(\alpha-\beta)=\frac32.
\]
Here $V_p\equiv6$ and $w\equiv-1\pmod7$ are both units, while
$S_p(2)=3$. Formula \eqref{eq:rec-H-reduction} has value zero at
$2$ because its two boundary contributions cancel. Keeping only the
first contribution would incorrectly predict unramified splitting.
\end{example}

\section{Elementary coefficient evaluations}
\label{sec:coefficient-applications}

Two translations of cubic powers give the derivatives used in this
section. The finite transformations of
Lemma~\ref{lem:finite-transformations} then give six binomial-sum
evaluations from these calculations.

\subsection{Two coefficients of a cubic}

Let $k$ be a field of odd characteristic $p$, put $m=(p-1)/2$, and
define
\[
 H(a,b)=[X^m](X^2+aX+b)^m,\qquad
 K(a,b)=[X^{m-1}](X^2+aX+b)^m.
\]
Here $[X^j]R(X)$ denotes the coefficient of $X^j$ in $R(X)$.

\begin{lemma}\label{lem:hasse-normalization}
Put $\Delta=a^2-4b$ and suppose $b\Delta\ne0$. At a zero of $H$,
\begin{equation}\label{eq:hasse-partials}
 H_a=-\frac K\Delta,\qquad H_b=\frac{aK}{2b\Delta}.
\end{equation}
Consequently, for a family $a=a(q)$, $b=b(q)$ regular at $q_0$
with $b(q_0)\Delta(q_0)\ne0$,
\begin{equation}\label{eq:hasse-deformation-factor}
 \left.\frac{d}{dq}H(a(q),b(q))\right|_{q=q_0}
 =\left.\frac{ab'-2ba'}{2b\Delta}K(a,b)\right|_{q=q_0}
 \quad\text{if }H(a(q_0),b(q_0))=0.
\end{equation}
If also $a\ne0$, put $t=4b/a^2$. Then
\begin{equation}\label{eq:hasse-to-hypergeometric}
 Q_{1/4,p}(t)=0,\qquad
 Q_{1/4,p}'(t)=\frac{a^{3-m}}{8b\Delta}K(a,b).
\end{equation}
All statements are in characteristic $p$.
\end{lemma}
\begin{proof}
Expansion of the two coefficients gives the integral identities
\[
 aH_a+2bH_b=mH,\qquad
 (m+1)K=b(2H_a+aH_b).
\]
At $H=0$, elimination and $2(m+1)=1$ in $k$ give
\eqref{eq:hasse-partials}. The chain rule gives
\eqref{eq:hasse-deformation-factor}.

For $a\ne0$, the same expansion gives
\begin{equation}\label{eq:648-coefficient-Q}
 H(a,b)=a^m Q_{1/4,p}(4b/a^2).
\end{equation}
Indeed, the coefficient of $a^{m-2j}b^j$ is
$\binom m{2j}\binom{2j}{j}$, and
$\binom m{2j}=\binom{4j}{2j}/16^j$ in $k$ for $2j\le m$.
The terms of $Q_{1/4,p}$ with $j>\lfloor p/4\rfloor$ vanish
modulo $p$. Differentiating \eqref{eq:648-coefficient-Q} with
respect to $b$ yields
$H_b=4a^{m-2}Q_{1/4,p}'(t)$, proving
\eqref{eq:hasse-to-hypergeometric}.
\end{proof}

\subsection{The sum with denominator \texorpdfstring{$648$}{648}}
\label{sec:sum648}
\label{subsec:genus-three-test}

For primes $p>3$ with $p\equiv3\pmod4$, put
\[
 C_p=\binom{(p-1)/2}{(p-3)/4}.
\]

The required congruence is due to Wang--Z.-W.~Sun
\cite[Theorem~5.2, equation~(5.15)]{WangSun2021}.

\begin{lemma}\label{lem:sum72}
For every prime $p>3$ with $p\equiv3\pmod4$,
\begin{equation}\label{eq:sum72}
 Q_{1/4,p}(8/9)
 =\sum_{k=0}^{p-1}\frac{\binom{2k}{k}\binom{4k}{2k}}{72^k}
 \equiv\leg6p\frac{p}{3C_p}\pmod{p^2}.
\end{equation}
\end{lemma}

The normalization agrees with the cited formula because
\[
 \binom{(p+1)/2}{(p+1)/4}
 =2\binom{(p-1)/2}{(p-3)/4}=2C_p.
\]

\begin{corollary}\label{cor:sum648}
For every prime $p>3$ with $p\equiv3\pmod4$,
\begin{equation}\label{eq:sum648}
 \sum_{k=0}^{p-1}
 \frac{\binom{2k}{k}^2\binom{4k}{2k}}{648^k}
 \equiv-\frac{5p^2}{36}
 \binom{(p-3)/2}{(p-3)/4}^{-2}\pmod{p^3}.
\end{equation}
\end{corollary}

This is the $648$ component of \cite[Conjecture~4.20(ii)]{LSun2020}.

\begin{proof}
Put $m=(p-1)/2$ and
\[
 R(X)=\bigl(X(X-1)(X-2)\bigr)^m,
\]
\[
 H_0=[X^{p-1}]R(X),\qquad K_0=[X^{p-2}]R(X).
\]
Since $\deg R=3m<2p-2$, the binomial theorem modulo $p$ gives
\begin{equation}\label{eq:648-translation}
 [Z^{p-1}]R(Z+1)=H_0,\qquad
 [Z^{p-2}]R(Z+1)=K_0-H_0.
\end{equation}
For the second equality, the degree $p-1$ term contributes
$\binom{p-1}{p-2}H_0=-H_0$; terms of degrees $p$ through $3m$
contribute zero. The first equality follows from the same expansion.
But
\[
 R(Z+1)=Z^m(Z^2-1)^m.
\]
Since $m$ is odd, the coefficient of $Z^{p-1}$ is zero, and the
coefficient of $Z^{p-2}$ is $(-1)^{(p+1)/4}C_p$. Thus
\begin{equation}\label{eq:648-HK}
 H_0=0,\qquad K_0=(-1)^{(p+1)/4}C_p,\qquad K_0^2=C_p^2.
\end{equation}
At $(a,b)=(-3,2)$ the two coefficients in
Lemma~\ref{lem:hasse-normalization} are $H_0,K_0$, and
$\Delta=1$. Euler's criterion and
$\leg2p=(-1)^{(p+1)/4}$ give
\begin{equation}\label{eq:genus-three-derivative}
 Q_{1/4,p}(8/9)=0,\qquad
 Q_{1/4,p}'(8/9)=\frac{27}{16}\leg6p C_p
 \quad\text{in }\Fp.
\end{equation}
For $p>7$, the quantities $t=8/9$, $1-t$, and $1-2t=-7/9$
are units. Since $c'=3/16$ and $t(1-t)=8/81$,
Theorem~\ref{thm:defect} gives
\begin{equation}\label{eq:genus-three-defect}
 F_{1/4,p}(32/81)
 \equiv Q_{1/4,p}(8/9)^2-\frac{2p^2}{3C_p^2}\pmod{p^3}.
\end{equation}
The two sums have denominators $648^k$ and $72^k$, respectively.

Squaring \eqref{eq:sum72} and substituting in
\eqref{eq:genus-three-defect} gives
\[
 \sum_{k=0}^{p-1}
 \frac{\binom{2k}{k}^2\binom{4k}{2k}}{648^k}
 \equiv\frac{p^2}{9C_p^2}-\frac{2p^2}{3C_p^2}
 =-\frac{5p^2}{9C_p^2}\pmod{p^3}.
\]
The identity
\[
 C_p=\frac{2(p-1)}{p+1}\binom{(p-3)/2}{(p-3)/4}
 \equiv-2\binom{(p-3)/2}{(p-3)/4}\pmod p
\]
proves \eqref{eq:sum648}. At $p=7$, direct summation gives
$196\pmod{343}$, which agrees with the displayed formula.
\end{proof}

The restriction $p\ne11$ in the combined statement of
\cite[Conjecture~4.20]{LSun2020} comes from its sum with denominator
$66^3$. The component \eqref{eq:sum648} also holds at $p=11$.

\begin{corollary}\label{cor:inverse648}
For every prime $p>3$ with $p\equiv3\pmod4$,
\begin{equation}\label{eq:inverse648}
 \sum_{k=0}^{p-2}
 \frac{\binom{2k}{k}^2\binom{4k}{2k}}{648^k(k+1)}
 \equiv-6\binom{(p-3)/2}{(p-3)/4}^{2}\pmod p.
\end{equation}
\end{corollary}
\begin{proof}
Put $F=F_{1/4,p}$, $Q=Q_{1/4,p}$, and let $T$ denote the sum in
\eqref{eq:inverse648}. Differentiate \eqref{eq:finiteclausen} and
evaluate at $t=8/9$. By \eqref{eq:sum72} and
\eqref{eq:genus-three-derivative},
\[
 7(\theta F)(32/81)
 \equiv-\frac{16}{9}Q(8/9)Q'(8/9)
 \equiv-p\pmod{p^2}.
\]
No division by $7$ is needed, so this also holds at $p=7$.
Sun's product identity \cite[Theorem~2.1]{Sun2026ProductsII}, with
$a=-1/4$ and $m=81/8$, gives
\[
 F(32/81)T\equiv F(32/81)^2
 -\frac{49}{6}\bigl((\theta F)(32/81)\bigr)^2+p^2
 \pmod{p^3}.
\]
Corollary~\ref{cor:sum648} therefore yields
\[
 -\frac{5p^2}{9C_p^2}T\equiv\frac56p^2\pmod{p^3}.
\]
After cancelling $p^2$, we obtain
$T\equiv-3C_p^2/2\pmod p$.
Since $C_p\equiv-2\binom{(p-3)/2}{(p-3)/4}\pmod p$, this is
\eqref{eq:inverse648}.
\end{proof}

For $p=x^2+4y^2\equiv1\pmod4$, Sun
\cite[Theorem~5.3]{Sun2026ProductsII} proves that the sum in
\eqref{eq:inverse648} is $-40y^2/3+2p\pmod{p^3}$, and hence is
$10x^2/3\pmod p$. Together these formulas cover
$p\equiv2\pmod3$: the classes $p\equiv5,11\pmod{12}$ use the
ordinary and supersingular formulas, respectively.

\subsection{Weighted congruences at CM parameters}

\begin{lemma}\label{lem:CM-weighted-inputs}
If $p>5$ and $p\equiv2\pmod3$, then
\begin{align}
 (5\theta+1)F_{1/4,p}(-16/9)&\equiv-p\pmod{p^2},
 \label{C419:weight4}\\
 (11\theta+1)F_{1/6,p}(4/125)
 &\equiv-\leg5p p\pmod{p^2}\qquad(p\ne11).
 \label{C419:weight6}
\end{align}
If $p>3$, $p\equiv3\pmod4$, and $p\ne7,11$, then
\begin{equation}\label{C420:weight}
 (63\theta+5)F_{1/6,p}(8/1331)
 \equiv-5\leg{33}p p\pmod{p^2}.
\end{equation}
\end{lemma}
\begin{proof}
We use the supersingular case of
\cite[Theorem~1 and Remark~2]{LCDLNS}, which gives
$(a\theta+1)F_{1/d,p}(\lambda)
\equiv-\leg{1-\lambda}p p\pmod{p^2}$.
Remark~2 allows parameters of absolute value greater than one,
including $-16/9$. The normalized weights are $a=5$, $11$, and
$63/5$, respectively, as recorded in the signature-four and
signature-six tables of \cite[pp.~4--5]{LAlmkvistAycock}.

For $h=2,3$, the map
\[
 X=x+\frac h{x+1},\qquad
 Y=y\left(1-\frac h{(x+1)^2}\right)
\]
is a degree-two isogeny from
$y^2=x^3+(h-3)x+h-2$ to
$Y^2=X^3-(4h+3)X+8h-2$.
The source curves for $h=2,3$ have CM by $\Q(i)$ and
$\Q(\sqrt{-3})$, respectively. Their Hasse coefficients vanish in
the stated prime classes: for $m=(p-1)/2$, the coefficients
$[x^{p-1}](x^3-x)^m$ and $[x^{p-1}](x^3+1)^m$ vanish by parity
and divisibility by $3$. The target curves consequently have good
supersingular reduction at these primes.

The families in \cite[Section~2]{LCDLNS} are
\begin{equation}\label{eq:CM-families}
 \widetilde E_4(t):y^2=x(x^2+x+t/4),\qquad
 \widetilde E_6(t):y^2+xy=x^3-t/432,
 \qquad \lambda=4t(1-t).
\end{equation}
After passage to short Weierstrass equations, the following scalings
$(X,Y)\mapsto(u^2X,u^3Y)$ identify the isogenous targets with these
families:
\[
 \begin{array}{c|c|c|c}
 \text{family}&t&h&u^2\\ \hline
 \widetilde E_4&-1/3&3&1/6\\[2pt]
 \widetilde E_6&(1-11\sqrt5/25)/2&3&\sqrt5/60\\[2pt]
 \widetilde E_6&(1-21\sqrt{33}/121)/2&2&\sqrt{33}/132.
 \end{array}
\]
Their discriminants are $4/27$, $1/54000$, and $1/66^3$.
The fields $\Q(\sqrt{1-\lambda})$ are, respectively,
$\Q$, $\Q(\sqrt5)$, and $\Q(\sqrt{33})$, and the stated primes
are unramified in them. The parameters and normalized weights are
$p$-adic units. Finally,
$1+16/9=(5/3)^2$, $1-4/125=121/125$, and
$1-8/1331=1323/1331$ have quadratic characters
$1$, $\leg5p$, and $\leg{33}p$, respectively. The cited theorem
gives the three congruences.
\end{proof}

\subsection{The sum with denominator \texorpdfstring{$66^3$}{66 cubed}}

\begin{corollary}\label{C420:66}
Let $p>3$ be a prime with $p\equiv3\pmod4$ and $p\ne11$. Then
\begin{align}
 \leg{33}p\sum_{k=0}^{p-1}
 \frac{\binom{2k}{k}\binom{3k}{k}\binom{6k}{3k}}{66^{3k}}
 &\equiv\frac{65p^2}{1452}
 \binom{(p-3)/2}{(p-3)/4}^{-2}\pmod{p^3},
 \label{C420:66-answer}\\
 \leg{33}p\sum_{k=0}^{p-2}
 \frac{\binom{2k}{k}\binom{3k}{k}\binom{6k}{3k}}
      {66^{3k}(k+1)}
 &\equiv-\frac{726}{5}
 \binom{(p-3)/2}{(p-3)/4}^{2}\pmod p.
 \label{C420:66-inverse-weight}
\end{align}
\end{corollary}

Together with Corollary~\ref{cor:sum648}, this proves the comparison
between the sums with denominators $648$ and $66^3$ in
\cite[Conjecture~4.20(ii)]{LSun2020}.

\begin{proof}
Assume first $p\ne7$. Put $m=(p-1)/2$, and use $C_p$ from
\eqref{eq:648-HK}. The expansion
\[
 [X^{p-1}]\bigl(X(X-1)(X-t)\bigr)^m=(-1)^mQ_{1/2,p}(t)
\]
and Lemma~\ref{lem:hasse-normalization}, with $a=-1-t$, $b=t$,
give
\[
 Q_{1/2,p}(2)=0,\qquad
 Q_{1/2,p}'(2)^2=\frac{C_p^2}{16}
 \quad\text{in }\Fp.
\]
Indeed, the derivative of the coefficient on the left at a zero is
$K/(2t(t-1))$. Differentiating finite Clausen twice therefore gives
\[
 F_{1/2,p}(-8)=(\theta F_{1/2,p})(-8)=0,\qquad
 (\theta^2F_{1/2,p})(-8)=\frac{C_p^2}{18}
 \quad\text{in }\Fp.
\]
Coefficient reversal \eqref{C49:reciprocal} gives the same
vanishing at $-1/8$, with
$(\theta^2 F_{1/2,p})(-1/8)=\leg2p C_p^2/18$ in $\Fp$.
In \eqref{L7:cubic}, set $z=-1/8$.
The prefactor is $(33/32)^m=\leg{66}p$, the transformed argument
is $8/1331$, and its logarithmic derivative is $21/11$.
Thus, writing $M_j=(\theta^jF_{1/6,p})(8/1331)$,
\begin{equation}\label{C420:66-moment}
 M_0=M_1=0,\qquad
 M_2=\leg{33}p\frac{121C_p^2}{7938}\ne0
 \quad\text{in }\Fp.
\end{equation}

The weighted congruence \eqref{C420:weight} and
Corollary~\ref{thm:binomial-lift}, with
$(D,H,M)=(1728,240,66^3)$, give
\[
 M_0M_2\equiv\frac{p^2}{2}
 \left(\frac{25}{63^2}-\frac{240}{66^3-1728}\right)
 =\frac{65p^2}{23814}\pmod{p^3}.
\]
Here $66^3-1728=2^3\,3^6\,7^2$, so the required denominators
are units. Dividing by \eqref{C420:66-moment} gives
$\leg{33}pM_0\equiv65p^2/(363C_p^2)\pmod{p^3}$.
The binomial identity used in the proof of
Corollary~\ref{cor:sum648} now gives \eqref{C420:66-answer}.
For the inverse-weighted sum, \eqref{eq:binomial-integral-moment}
for the fourth row and \eqref{C420:66-moment} give
\[
 \leg{33}p T(66^3)
 \equiv-\frac{66^3-1728}{120}\frac{121C_p^2}{7938}
 =-\frac{363C_p^2}{10}\pmod p.
\]
Since $C_p\equiv-2\binom{(p-3)/2}{(p-3)/4}\pmod p$,
this proves \eqref{C420:66-inverse-weight}.
For $p=7$, direct summation gives $M_0\equiv49\pmod{343}$
and $T(66^3)\equiv4\pmod7$, verifying both congruences.
\end{proof}

\subsection{The sums with denominators \texorpdfstring{$16$ and $256$}{16 and 256}}
\label{sec:sum16-256}

The same coefficient calculation proves both evaluations in
\cite[Conjecture~4.9(ii)]{LSun2020}. The weighted inputs follow from
finite summation: the first is a Wilf--Zeilberger congruence of
Guillera--Zudilin, and the second follows from a terminating
identity recorded by Long.

\begin{theorem}\label{C49:main}
Let $p>3$ be a prime with $p\equiv2\pmod3$, and put
\[
 C=\binom{(p-1)/2}{(p-5)/6},\qquad \epsilon=(-1)^{(p-1)/2}.
\]
Then
\begin{equation}\label{C49:sums}
 \sum_{k=0}^{p-1}\frac{\binom{2k}{k}^3}{16^k}
 \equiv-8\epsilon
 \sum_{k=0}^{p-1}\frac{\binom{2k}{k}^3}{256^k}
 \equiv-\frac{p^2}{C^2}\pmod{p^3}.
\end{equation}
\end{theorem}

\begin{proof}
Write $p=6n+5$ and $m=(p-1)/2=3n+2$, so $C=\binom mn$.
Put
\[
 F(z)=F_{1/2,p}(z),\qquad Q(t)=Q_{1/2,p}(t),\qquad
 M_j=(\theta^jF)(4),\qquad R_j=(\theta^jF)(1/4).
\]
Thus $M_0$ and $R_0$ are the two sums in \eqref{C49:sums}.

\smallskip
\noindent\emph{The two weighted sums.}
We need only
\begin{equation}\label{C49:weights}
 3M_1+M_0\equiv p\pmod{p^2},\qquad
 6R_1+R_0\equiv\epsilon p\pmod{p^2}.
\end{equation}
The first is the reduction modulo $p^2$ of
\cite[Main theorem, equation~(10)]{C49GuilleraZudilin}.
For the second, Long's finite identity
\cite[Lemma~4.2]{C49Long} is
\begin{equation}\label{C49:finite256}
 \sum_{k=0}^{m}(6k+1)
 \frac{(1/2)_k((1-p)/2)_k((1+p)/2)_k}
 {k!(1-p/4)_k(1+p/4)_k\,4^k}
 =\epsilon p.
\end{equation}
For $0\le k\le m$, pairing the factors with opposite signs of $p$
gives
\[
 ((1-p)/2)_k((1+p)/2)_k\equiv(1/2)_k^2,\qquad
 (1-p/4)_k(1+p/4)_k\equiv(k!)^2\pmod{p^2}.
\]
All denominators are units. Hence \eqref{C49:finite256} gives the
second congruence in \eqref{C49:weights} with upper limit $m$.
Both weighted sums may be extended to $p-1$, since
$p^3\mid\binom{2k}{k}^3$ for $m<k<p$.

\smallskip
\noindent\emph{The derivative at $4$.}
Work in $\overline{\Fp}$. Choose $t_0$ with
$t_0^2-t_0+1=0$, and set
\[
 f_t(X)=X(X-1)(X-t),\qquad
 H(t)=[X^{p-1}]f_t(X)^m,\qquad
 K(t)=[X^{p-2}]f_t(X)^m.
\]
Expansion gives
\begin{equation}\label{C49:H-Q}
 H(t)=(-1)^m\sum_{k=0}^{m}\binom mk^2t^k=\epsilon Q(t).
\end{equation}
The substitution $X=Z+(1+t_0)/3$ gives
\[
 f_{t_0}(X)=Z^3+B,\qquad B=\frac{2t_0-1}{9},\qquad
 B^2=-\frac1{27}.
\]
Since $\deg f_{t_0}^m=3m<2p-2$, the binomial theorem, as in
\eqref{eq:648-translation}, shows that translation preserves the
coefficient of degree $p-1$; it changes the coefficient of degree
$p-2$ by a multiple of the first. Since $p-1=6n+4$ is not divisible
by $3$, comparison with $(Z^3+B)^m$ therefore gives
\begin{equation}\label{C49:HK}
 H(t_0)=0,\qquad
 K(t_0)=\binom m{n+1}B^{n+1}=2CB^{n+1}.
\end{equation}
To differentiate before specializing $t$, apply
Lemma~\ref{lem:hasse-normalization} with $a=-1-t$, $b=t$, and
$\Delta=(t-1)^2$. Since $t_0(t_0-1)\ne0$, it gives
\[
 H'(t_0)=\frac{K(t_0)}{2t_0(t_0-1)}=-\frac{K(t_0)}2.
\]
Also $\epsilon=(-1)^n$ and $\leg3p=-\epsilon$, because
$p\equiv2\pmod3$. Euler's criterion now gives
\[
 B^{2n+2}=\left(-\frac1{27}\right)^{n+1}
 =\frac{(-1)^{n+1}}{3^{(p+1)/2}}=\frac13.
\]
Together with \eqref{C49:H-Q}--\eqref{C49:HK}, this proves
\begin{equation}\label{C49:Q-derivative}
 Q(t_0)=0,\qquad Q'(t_0)^2=\frac{C^2}{3}.
\end{equation}
Since $4t_0(1-t_0)=4$, the finite Clausen identity and its first
two derivatives give
\begin{equation}\label{C49:M2}
 M_0\equiv M_1\equiv0\pmod p,\qquad
 M_2\equiv
 2\left(\frac{t_0(1-t_0)}{1-2t_0}\right)^2Q'(t_0)^2
 =-\frac{2C^2}{9}\pmod p.
\end{equation}
Here $t_0(1-t_0)=1$ and $(1-2t_0)^2=-3$, so all the displayed
denominators are nonzero for $p>3$.

\smallskip
\noindent\emph{The reciprocal value and the lift.}
Apply $\theta$ zero, one, and two times to \eqref{C49:reciprocal},
and then set $z=4$. Since $4^m=1$ in $\Fp$, this gives
\begin{equation}\label{C49:R2}
 R_0\equiv R_1\equiv0\pmod p,\qquad
 R_2\equiv\epsilon M_2\equiv-\frac{2\epsilon C^2}{9}\pmod p.
\end{equation}
The terms containing $R_0$ and $R_1$ disappear in the second
derivative. Apply Corollary~\ref{thm:binomial-lift} to the first row
of Table~\ref{tab:binomial-families}, so $D=64$ and $H=16$.
For $M=16$, use $(A,B,\rho)=(3,1,1)$; for $M=256$, use
$(A,B,\rho)=(6,1,\epsilon)$. The hypotheses hold because
$16-64=-48$ and $256-64=192$ are units for $p>3$.
The two congruences in \eqref{C49:weights} therefore give
\[
 \begin{aligned}
 M_0M_2&\equiv\frac{p^2}{2}
 \left(\frac19-\frac{16}{16-64}\right)
 =\frac{2p^2}{9}\pmod{p^3},\\
 R_0R_2&\equiv\frac{p^2}{2}
 \left(\frac1{36}-\frac{16}{256-64}\right)
 =-\frac{p^2}{36}\pmod{p^3}.
 \end{aligned}
\]
Since $C$ is a unit modulo $p$, division using
\eqref{C49:M2} and \eqref{C49:R2} gives
\[
 M_0\equiv-\frac{p^2}{C^2},\qquad
 R_0\equiv\frac{\epsilon p^2}{8C^2}\pmod{p^3}.
\]
\end{proof}

The cases with a factor $1/(k+1)$ below are the reductions modulo $p$
of the first congruences in
\cite[Conjectures~5.9 and~5.10]{LSun2022}.

\begin{corollary}\label{C49:inverse-weight}
Let $p>3$ be a prime with $p\equiv2\pmod3$, and put
$C=\binom{(p-1)/2}{(p-5)/6}$ and $\epsilon=(-1)^{(p-1)/2}$.
Then, modulo $p$,
\begin{equation}\label{C49:inverse-weight-evaluation}
 \begin{aligned}
 \sum_{k=0}^{(p-1)/2}\frac{\binom{2k}{k}^3}{16^k(k+1)}
 &\equiv-\frac{4C^2}{3},
 &\epsilon\sum_{k=0}^{(p-1)/2}
 \frac{\binom{2k}{k}^3}{256^k(k+1)}
 &\equiv\frac{16C^2}{3},\\
 \sum_{k=0}^{(p-1)/2}\frac{\binom{2k}{k}^3}{16^k(k+1)^2}
 &\equiv-8C^2,
 &\epsilon\sum_{k=0}^{(p-1)/2}
 \frac{\binom{2k}{k}^3}{256^k(k+1)^2}
 &\equiv32C^2,\\
 \sum_{k=0}^{(p-1)/2}\frac{\binom{2k}{k}^3}{16^k(k+1)^3}
 &\equiv2-32C^2,
 &\epsilon\sum_{k=0}^{(p-1)/2}
 \frac{\binom{2k}{k}^3}{256^k(k+1)^3}
 &\equiv128C^2+32\epsilon.
 \end{aligned}
\end{equation}
\end{corollary}

\begin{proof}
Take $C_k=\binom{2k}{k}^3$ in the notation of
Section~\ref{sec:binomial-lifting}.
Equations~\eqref{C49:sums} and~\eqref{C49:weights} give
$S_1(16)\equiv p/3$ and
$S_1(256)\equiv\epsilon p/6\pmod{p^2}$.
Sun's product congruence \cite[Theorem~2.1]{Sun2026ProductsII},
with $a=-1/2$ and $m=1,16$, therefore gives
\[
 S_0(16)T(16)\equiv\frac{4p^2}{3},\qquad
 S_0(256)T(256)\equiv\frac{2p^2}{3}\pmod{p^3}.
\]
Substitute \eqref{C49:sums} and divide by $p^2$ to obtain the
two congruences with denominator $k+1$.
The sums defining $T(16)$ and $T(256)$ may be truncated at
$(p-1)/2$, since their remaining terms are divisible by $p^3$.
Substituting these residues into \eqref{eq:cubic-inverse-powers},
with $M=16,256$, gives the four remaining congruences.
\end{proof}

\subsection{The sums with denominators \texorpdfstring{$-144$ and $54000$}{-144 and 54000}}
\label{sec:sum144-54000}

The same two derivatives give both evaluations in
\cite[Conjecture~4.19(ii)]{LSun2020}.

\begin{corollary}\label{C419:main}
Let $p>5$ be a prime with $p\equiv2\pmod3$, and put
$C=\binom{(p-1)/2}{(p-5)/6}$. Then
\begin{equation}\label{C419:sums}
 \begin{aligned}
 \sum_{k=0}^{p-1}
 \frac{\binom{2k}{k}^2\binom{4k}{2k}}{(-144)^k}
 &\equiv25\leg5p
 \sum_{k=0}^{p-1}
 \frac{\binom{2k}{k}\binom{3k}{k}\binom{6k}{3k}}{54000^k}\\
 &\equiv\frac{p^2}{C^2}\pmod{p^3}.
 \end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
First suppose $p\ne11$. Write $m=(p-1)/2$,
$\epsilon=(-1)^m$, and $\chi=\leg5p$, and put
\[
 M_j=(\theta^jF_{1/4,p})(-16/9),\qquad
 N_j=(\theta^jF_{1/6,p})(4/125).
\]
Equations~\eqref{C49:M2} and~\eqref{C49:R2} give double zeros of
$\overline F_{1/2,p}$ at $4$ and $1/4$, with second moments
$-2C^2/9$ and $-2\epsilon C^2/9$.
In \eqref{C419:quadratic}, at $z=4$, the prefactor is
$(-3)^m=-1$ and the logarithmic derivative of the argument is $-5/3$.
In \eqref{L7:cubic}, at $z=1/4$, these quantities are
$(15/16)^m=-\epsilon\chi$ and $11/5$.
Differentiating the two identities at these double zeros therefore gives
\begin{equation}\label{C419:moments}
 M_0=M_1=N_0=N_1=0,\qquad
 M_2=\frac{2C^2}{25},\qquad
 N_2=\frac{50\chi C^2}{1089}
 \quad\text{in }\Fp.
\end{equation}
The weighted inputs \eqref{C419:weight4} and~\eqref{C419:weight6}
and Corollary~\ref{thm:binomial-lift} give
\[
 \begin{aligned}
 M_0M_2&\equiv\frac{p^2}{2}
 \left(\frac1{25}-\frac{48}{-144-256}\right)
 =\frac{2p^2}{25}\pmod{p^3},\\
 N_0N_2&\equiv\frac{p^2}{2}
 \left(\frac1{121}-\frac{240}{54000-1728}\right)
 =\frac{2p^2}{1089}\pmod{p^3}.
 \end{aligned}
\]
The denominators are units, since $-144-256=-400$ and
$54000-1728=2^4 3^3 11^2$.
Since $C$ is a unit, division using \eqref{C419:moments} proves
\eqref{C419:sums}.
The calculation for $M_0$ also applies at $p=11$; for the second sum,
direct summation gives $N_0\equiv605\pmod{1331}$, which agrees
with $p^2/(25\chi C^2)$ because $\chi=1$ and $C=5$.
\end{proof}

\section{The congruence with denominator \texorpdfstring{$1458$}{1458}}
\label{sec:cancellation1458}

In this application the two terms in
\eqref{eq:binomial-weighted-lift} cancel, so no second derivative
needs to be evaluated. We use the notation of
Corollary~\ref{thm:binomial-lift} with
\[
 C_k=\binom{2k}{k}^{2}\binom{3k}{k},\qquad D=108,\qquad H=24.
\]
We give the CM proof of the next two congruences after the
deduction modulo $p^3$.

\begin{lemma}\label{lem:1458-inputs}
Let $p>5$ be prime with $p\equiv2\pmod3$. Then
\begin{align}
 S_0(1458)&\equiv0\pmod{p^2},\label{C1458:input-vanishing}\\
 15S_1(1458)+2S_0(1458)
 &\equiv2(-1)^{(p-1)/2}p\pmod{p^2}.
 \label{C1458:weighted}
\end{align}
\end{lemma}

\begin{corollary}\label{C1458:vanishing}
For every prime $p>3$ with $p\equiv2\pmod3$,
\[
 \sum_{k=0}^{p-1}
  \frac{\binom{2k}{k}^{2}\binom{3k}{k}}{1458^k}
 =F_{1/3,p}(2/27)\equiv0\pmod{p^3}.
\]
\end{corollary}

This is \cite[Conjecture~6.9]{LSunDomb2015}.
\begin{proof}
For $p>5$, the denominator $1458$ and the difference
$1458-D=1350$ are units. Apply Corollary~\ref{thm:binomial-lift}
using Lemma~\ref{lem:1458-inputs}, with
$A=15$, $B=2$, and $\rho=2(-1)^{(p-1)/2}$. The factor in
\eqref{eq:binomial-weighted-lift} is
\[
 \frac{\rho^2}{A^2}-\frac{H}{1458-D}
 =\frac4{225}-\frac{24}{1350}=0.
\]
This proves the congruence for $p>5$. At $p=5$, the five summands
are $1,89,110,50,0\pmod{125}$, whose sum is zero.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:1458-inputs}]
Ramanujan's formula
\cite[\S14, first displayed series]{C1458Ramanujan} is
\[
 \sum_{k\ge0}(15k+2)
 \frac{(1/2)_k(1/3)_k(2/3)_k}{(k!)^3}
 \left(\frac2{27}\right)^k=\frac{27}{4\pi}.
\]
The associated hypergeometric elliptic curve is
\[
 E:\ y^2+xy+(t/27)y=x^3,\qquad
 t=(9-5\sqrt3)/18.
\]
Its invariants are
\[
 \Delta(E)=\frac{t^3(1-t)}{27^3},\qquad
 j(E)=1417905000+818626500\sqrt3.
\]
The latter is the Galois conjugate of the singular modulus of
discriminant $-48$ listed in
\cite[Table~1, p.~170]{C1458KumarKuwata}. Thus $E$ has CM by an
order in $\mathbb Q(\sqrt{-3})$, and the primes under consideration
are supersingular. Since $t(1-t)=1/54$, the displayed model has
good reduction at every prime above $p>3$. Also
$\mathbb Q(\sqrt{1-2/27})=\mathbb Q(\sqrt3)$ is unramified at
$p>3$, and $2/27$ and $15/2$ are $p$-adic units for $p>5$.
The CM congruences of Chisholm--Deines--Long--Nebe--Swisher,
in the form \cite[Theorems~2.1 and~2.2]{BRSTT}, therefore give
\[
 F_{1/3,p}(2/27)\equiv0\pmod{p^2},\qquad
 (15\theta+2)F_{1/3,p}(2/27)
     \equiv2(-1)^{(p-1)/2}p\pmod{p^2}.
\]
Their sign is
$-\leg{25/27}{p}=-\leg3p=(-1)^{(p-1)/2}$ for $p\equiv2\pmod3$.
\end{proof}

\section{The level-five congruences}\label{sec:level5}

For an odd prime $p$, set
\[
 S_p=F_{1/4,p}(-1/4)
 =\sum_{k=0}^{p-1}
   \frac{\binom{2k}{k}^{2}\binom{4k}{2k}}{(-1024)^k},
 \qquad
 R_{20}(p)=\binom{(p-1)/2}{\lfloor p/20\rfloor}
           \binom{(p-1)/2}{\lfloor3p/20\rfloor}.
\]
Both binomial coefficients in $R_{20}(p)$ are $p$-adic units.
The following result proves the four inert cases of
\cite[Conjecture~5.26]{LSun2022}.

\begin{theorem}\label{L5:theorem}
Let $p\equiv11,13,17,19\pmod{20}$ be prime. Then
\begin{equation}\label{L5:congruences}
 S_p\equiv\frac{p^2}{R_{20}(p)}
 \begin{cases}
  2,&p\equiv11\pmod{20},\\
  2/9,&p\equiv13\pmod{20},\\
  6/7,&p\equiv17\pmod{20},\\
  2/21,&p\equiv19\pmod{20}
 \end{cases}
 \pmod{p^3}.
\end{equation}
\end{theorem}

The split cases of the same conjecture are covered by
Beukers \cite[Corollary~1.19]{LBeukers} and Sun--Ye
\cite[Theorem~1.6, $m=5$]{LSunYe}.
For the weighted input, Zudilin's finite telescoping proof
\cite[equation~(9), Theorem~3 and its proof]{LZudilin} gives
\begin{equation}\label{L5:weighted}
 \bigl((20\theta+3)F_{1/4,p}\bigr)(-1/4)
 \equiv3(-1)^{(p-1)/2}p\pmod{p^3},
\end{equation}
for every odd prime $p$. This uses the full truncation $0\le k<p$;
only its reduction modulo $p^2$ is needed below. We evaluate the
remaining derivative by rational substitutions and coefficient extraction.

\subsection{Coefficient extraction under a rational substitution}

\begin{lemma}\label{L5:substitution}
Let $k$ be an algebraically closed field of odd characteristic $p$, and
put $m=(p-1)/2$. Suppose that $f\in k[x]$, $g\in k[t]$ with
$\deg g=3$, and $T,V\in k(x)$ satisfy
$g(T)=V^2f$ and $T'V\ne0$. Set
\[
 B=T'/V,\qquad H=[t^{p-1}]g(t)^m,\qquad
 K=[t^{p-2}]g(t)^m,\qquad
 \mathcal S_x=-\left(\frac{d}{dx}\right)^{p-1}.
\]
Then
\begin{equation}\label{L5:substitution-coefficients}
 \mathcal S_x(Bf^m)=HB^p,\qquad
 \mathcal S_x(TBf^m)=KB^p.
\end{equation}
For a polynomial $A$, the operator is given by
\begin{equation}\label{L5:selector}
 \mathcal S_x A=
 \sum_{i\ge1}[x^{pi-1}]A\,x^{p(i-1)}.
\end{equation}
\end{lemma}
\begin{proof}
Formula \eqref{L5:selector} follows by differentiating monomials and
using $(p-1)!=-1$ in $k$. Every rational function can be written as
\[
 A(t)=\sum_{j=0}^{p-1}A_j(t)^pt^j,
 \qquad A_j(t)\in k(t).
\]
Indeed, multiply its numerator by the $(p-1)$st power of its
denominator and group the resulting exponents modulo $p$.
This decomposition also shows that $(d/dx)^p=0$ on $k(x)$.

Factoring $T$ over $k$ gives $T'/T=\sum_a e_a/(x-a)$, with
$e_a\in\Fp$. Differentiation therefore gives
\[
 \mathcal S_x(T'/T)=(T'/T)^p,
 \qquad
 \mathcal S_x(T^{p-1}T')=(T')^p.
\]
In the decomposition of $A(T)T'$, the terms with $j<p-1$ are
derivatives of $A_j(T)^pT^{j+1}/(j+1)$ and are killed by
$\mathcal S_x$. The remaining term gives
\begin{equation}\label{L5:change-variables}
 \mathcal S_x\bigl(A(T)T'\bigr)
 =(T')^p(\mathcal S_tA)(T).
\end{equation}
Finally,
$Bf^m=V^{-p}g(T)^mT'$.
Both $g(t)^m$ and $tg(t)^m$ have degree less than $2p-1$, so their
images under $\mathcal S_t$ are $H$ and $K$, respectively.
Equation \eqref{L5:change-variables} proves
\eqref{L5:substitution-coefficients}.
\end{proof}

\subsection{The Legendre polynomial derivative}

Write $P_n$ for the Legendre polynomial normalized by $P_n(1)=1$.

\begin{proposition}\label{L5:derivative}
Let $p$ satisfy the hypotheses of Theorem~\ref{L5:theorem}, put
$n=\lfloor p/4\rfloor$, and choose $\sigma^2=5$ in
$\overline{\Fp}$. Then $P_n(\sigma/2)=0$, and
\begin{equation}\label{L5:derivative-values}
 P_n'(\sigma/2)^2=R_{20}(p)
 \begin{cases}
  3/5,&p\equiv11\pmod{20},\\
  27/5,&p\equiv13\pmod{20},\\
  7/5,&p\equiv17\pmod{20},\\
  63/5,&p\equiv19\pmod{20}
 \end{cases}
 \quad\text{in }\overline{\Fp}.
\end{equation}
\end{proposition}
\begin{proof}
Work over $k=\overline{\Fp}$ and put $m=(p-1)/2$.
Choose $r$ with $r^2=\sigma$, so that $r^4=5$, and set
\[
 \begin{gathered}
 f=x^{11}-x,\qquad u=x-x^{-1},\qquad
 T=u+r^2/u,\qquad V=\frac{u+r}{x^3u^2},\\
 g(t)=(t+2r)(t^2+5-2r^2),\qquad
 B=x^4-rx^3-rx-1.
 \end{gathered}
\]
These substitutions arise from quotient maps of the family studied in
\cite[Sections~1--2]{Novoselov}. The rational identities needed here are
\[
 u^5+5u^3+5u=x^5-x^{-5},\qquad
 T+2r=\frac{(u+r)^2}{u},\qquad
 T^2+5-2r^2=\frac{u^4+5u^2+5}{u^2}.
\]
They give $g(T)=V^2f$, while differentiation gives $T'/V=B$.
For the second coefficient, use
\begin{equation}\label{L5:rational-reduction}
 \begin{gathered}
 TB=W+(r^{-1}-r)B+fR'+\tfrac12f'R,\\
 W=x^5-\frac3r x^6-\frac7r x^8-9x^9,
 \qquad R=\frac2x+\frac2{r(x^2-1)}.
 \end{gathered}
\end{equation}
Before imposing $r^4=5$, subtraction of the right side from the left
gives $-x^2(r^4-5)(x^2+1)/(r(x^2-1))$, which verifies the identity.

Let $H,K$ be the coefficients in Lemma~\ref{L5:substitution}.
The expansion
\begin{equation}\label{L5:sparse}
 f^m=\sum_{a=0}^m(-1)^{m-a}\binom ma x^{m+10a}
\end{equation}
shows that a term $x^{j-1}$ of $B$ or $W$ contributes to the
coefficient of $x^{p(i-1)}$ in \eqref{L5:selector} only when
$j\equiv pi-m\pmod{10}$. Since $p\ge11$, the degree bounds permit
only $1\le i\le5$. Write $p=20q+\rho$, with
$\rho\in\{11,13,17,19\}$, and set $D_i=[x^{pi-1}](Wf^m)$.
The relevant residues and coefficients are
\begin{equation}\label{L5:sparse-table}
 \begin{array}{c|c|cc|c}
 \rho&(pi-m)_{i=1}^5\pmod{10}&j_1&j_2&D_1D_2/R_{20}(p)\\ \hline
 11&(6,7,8,9,0)&6&7&3/r\\
 13&(7,0,3,6,9)&7&10&-27/r\\
 17&(9,6,3,0,7)&9&6&-7/r\\
 19&(0,9,8,7,6)&10&9&63/r
 \end{array}
\end{equation}
None of the residues in the second column belongs to $\{1,2,4,5\}$,
the indices occurring in $B$. Thus $\mathcal S_x(Bf^m)=0$, and
\eqref{L5:substitution-coefficients} gives $H=0$.
For $W$, exactly one index contributes to each of the first two
coefficients; these are $j_1,j_2$ in the table. Their binomial indices
in \eqref{L5:sparse} are $q$ and $\lfloor3p/20\rfloor$.
Multiplying the corresponding coefficients of $W$ and the signs
$(-1)^{m-q}$ and $(-1)^{m-\lfloor3p/20\rfloor}$ gives the last column.

Multiplication of $fR'+f'R/2$ by $f^m$ gives $(Rf^{m+1})'$,
because $m+1=1/2$ in $k$. This term is killed by $\mathcal S_x$,
as is $(r^{-1}-r)Bf^m$. Applying
\eqref{L5:substitution-coefficients} to
\eqref{L5:rational-reduction} and comparing the constant and $x^p$
coefficients gives
\begin{equation}\label{L5:D-relation}
 D_1=-K,\qquad D_2=-r^pK,\qquad D_1D_2=r^pK^2.
\end{equation}

Put $h=-r^2/2$ and $f_h(X)=X(X^2+4X+2(1-h))$. Then
$g(-rX-2r)=-r^3f_h(X)$.
Write
\[
 H_h=[X^{p-1}]f_h(X)^m,\qquad
 K_h=[X^{p-2}]f_h(X)^m.
\]
For a polynomial $A$ of degree less than $2p-2$, binomial expansion gives
\[
 \begin{aligned}
 [X^{p-1}]A(aX+b)&=a^{p-1}[X^{p-1}]A,\\
 [X^{p-2}]A(aX+b)&=
 a^{p-2}\bigl([X^{p-2}]A-b[X^{p-1}]A\bigr).
 \end{aligned}
\]
Applying these identities to $A=g^m$, using $H=0$, yields
\begin{equation}\label{L5:scaling}
 H_h=0,\qquad K_h^2=\frac{K^2}{r^{p+1}}.
\end{equation}
Expansion of the central coefficient gives
\begin{equation}\label{L5:H-Legendre}
 H_h=\sum_{a=0}^{n}\binom{2a}{a}\binom{4a}{2a}
        \left(\frac{1-h}{128}\right)^a=P_n(h).
\end{equation}
For the first equality, use $4^m=1$ and
$\binom m{2a}=\binom{4a}{2a}/16^a$ in $\Fp$.
The second follows from the terminating expression
$P_n(h)={}_2F_1(-n,n+1;1;(1-h)/2)$ and
$\{-n,n+1\}=\{1/4,3/4\}$ in $\Fp$.
Since $h^2=5/4$, the product $b\Delta=16(1-h^2)$ is nonzero for
$a=4$, $b=2(1-h)$, and $\Delta=8(1+h)$.
Lemma~\ref{lem:hasse-normalization}, applied at $H_h=0$, gives
\begin{equation}\label{L5:K-derivative}
 K_h=-4(1-h^2)P_n'(h)=P_n'(h),
\end{equation}
where the last equality uses $h^2=5/4$.

Combining \eqref{L5:D-relation} and \eqref{L5:scaling}, we obtain
$K_h^2=D_1D_2/r^{2p+1}$.
Thus the last column of \eqref{L5:sparse-table} must be divided by
$r^{2p+1}$. Since
\[
 r^{2p+2}=5^{(p+1)/2}=5\leg{5}{p},
\]
and $\leg{5}{p}=+1,-1,-1,+1$ in the four rows, this gives the four
values in \eqref{L5:derivative-values}.
Finally, $h=-\sigma/2$ and
$P_n(-x)=(-1)^nP_n(x)$ show that the vanishing and squared derivative
have the stated values at $\sigma/2$ as well.
\end{proof}

\subsection{The congruence modulo \texorpdfstring{$p^3$}{p cubed}}

\begin{proof}[Proof of Theorem~\ref{L5:theorem}]
Put $n=\lfloor p/4\rfloor$, choose $\sigma^2=5$, and write
$M_j=(\theta^jF_{1/4,p})(-1/4)$ for $j=0,1,2$.
The terminating Clausen identity, reduced modulo $p$, gives
\begin{equation}\label{L5:Clausen}
 F_{1/4,p}(1-x^2)=P_n(x)^2\qquad\text{in }\Fp[x].
\end{equation}
Its terminating parameters $-n,n+1$ reduce to $1/4,3/4$ in some
order, and the coefficients of $F_{1/4,p}$ beyond $n$ vanish modulo $p$.
At $x=\sigma/2$ the argument is $-1/4$.
Proposition~\ref{L5:derivative} and two differentiations of
\eqref{L5:Clausen} give
\begin{equation}\label{L5:second-moment}
 M_0=M_1=0,\qquad
 M_2=\frac{(-1/4)^2}{2(\sigma/2)^2}P_n'(\sigma/2)^2
     =\frac1{40}P_n'(\sigma/2)^2\ne0
 \quad\text{in }\Fp.
\end{equation}
The squared derivative lies in $\Fp$ by
\eqref{L5:derivative-values}.

Apply Corollary~\ref{thm:binomial-lift} to the third binomial family,
with $M=-1024$, $D=256$, $H=48$, $A=20$, $B=3$, and
$\rho=3(-1)^{(p-1)/2}$ from \eqref{L5:weighted}.
All required denominators are units since $p\ge11$.
Formula \eqref{eq:binomial-weighted-lift} gives
\[
 S_pM_2\equiv\frac{p^2}{2}
       \left(\frac9{400}+\frac3{80}\right)
       =\frac3{100}p^2\pmod{p^3}.
\]
Only $M_2\bmod p$ is needed to divide this congruence. Hence
\[
 S_p\equiv\frac65\frac{p^2}{P_n'(\sigma/2)^2}\pmod{p^3}.
\]
Substitution of \eqref{L5:derivative-values} proves
\eqref{L5:congruences}.
\end{proof}

\begin{corollary}[A reciprocal weight]\label{L5:reciprocal}
Let $p\equiv11,13,17,19\pmod{20}$ be prime. Then
\begin{equation}\label{L5:reciprocal-values}
 \sum_{k=0}^{p-1}
 \frac{\binom{2k}{k}^{2}\binom{4k}{2k}}{(-1024)^k(k+1)}
 \equiv R_{20}(p)
 \begin{cases}
  4/5,   &p\equiv11\pmod{20},\\
  36/5,  &p\equiv13\pmod{20},\\
  28/15, &p\equiv17\pmod{20},\\
  84/5,  &p\equiv19\pmod{20}
 \end{cases}
 \pmod p.
\end{equation}
\end{corollary}
\begin{proof}
We prove the four inert cases of the first congruence in
\cite[Conjecture~5.27]{LSun2022}. Retain the notation of the proof
of Theorem~\ref{L5:theorem}.
For the third row of Table~\ref{tab:binomial-families},
$S_j(-1024)=M_j$ for $j=0,1,2$.
Since $M_0\equiv M_1\equiv0\pmod p$,
\eqref{eq:binomial-integral-moment} and \eqref{L5:second-moment} give
\[
 T(-1024)\equiv-\frac{2(-1024-256)}{48}M_2
 \equiv\frac43 P_n'(\sigma/2)^2\pmod p.
\]
The sum defining $T(-1024)$ stops at $p-2$. At $k=p-1$ the numerator
is $(4p-4)!/((p-1)!)^4$, of valuation three, so the additional
summand has valuation two. Substitution of
\eqref{L5:derivative-values} proves \eqref{L5:reciprocal-values}.
\end{proof}

\section{The level-seven congruences}
\label{L7:section}

We compute the signed derivative of an elliptic Hasse invariant from
two multinomial coefficients in a deformation of the Klein quartic.
The calculation uses the pullback of an elliptic differential and
Cartier functoriality. Elliptic quotients of the Klein quartic are
classical; see Elkies \cite[Section~2.1]{Elkies}.
Together with weighted congruences from a CM theorem, this proves
Sun's Conjectures~4.8(ii) and~4.25 and the three binomial sum
evaluations with denominators $81$, $-3969$, and $-3375$ in
Conjecture~4.17(ii) of \cite{LSun2020}. Its printed normalized
comparison requires the exclusion of $47$, as explained below.

Throughout this section put
\[
 m=\lfloor p/7\rfloor,\qquad n=(p-1)/2,\qquad
 B_p=\binom{3m}{m},
\]
and define
\begin{align*}
 U_p&=Q_{1/4,p}(64/63)
   =\sum_{k=0}^{p-1}\frac{\binom{2k}{k}\binom{4k}{2k}}{63^k},\\
 S_{4,p}&=F_{1/4,p}(-256/3969)
   =\sum_{k=0}^{p-1}\frac{\binom{2k}{k}^2\binom{4k}{2k}}{(-3969)^k},\\
 S_{6,p}&=F_{1/6,p}(-64/125)
   =\sum_{k=0}^{p-1}
      \frac{\binom{2k}{k}\binom{3k}{k}\binom{6k}{3k}}{(-3375)^k}.
\end{align*}

\begin{theorem}\label{L7:main}
Let $p>3$ be a prime with $p\equiv3,5,6\pmod7$, and write
$r=p\bmod7$.  With the constants in the following table,
\[
 \begin{array}{c|ccc}
 r&u_r&a_r&b_r\\ \hline
 3&1/3&7/36&-47/75\\[1pt]
 5&-1/4&7/64&-141/400\\[1pt]
 6&5/66&175/17424&-47/1452
 \end{array}
\]
one has
\begin{equation}\label{L7:answers}
 \leg p3 U_p\equiv\frac{u_rp}{B_p}\pmod{p^2},\qquad
 S_{4,p}\equiv\frac{a_rp^2}{B_p^2}\pmod{p^3}.
\end{equation}
Moreover,
\begin{equation}\label{L7:seven-fourths}
 S_{4,p}\equiv\frac74U_p^2\pmod{p^3}.
\end{equation}
For $p>7$ the signature-six evaluation is
\begin{equation}\label{L7:six-answer}
 \leg{-15}p S_{6,p}\equiv\frac{b_rp^2}{B_p^2}\pmod{p^3}.
\end{equation}
All denominators in the applicable formulas are units at the stated primes.
\end{theorem}

The first assertion is Conjecture~4.25.  For $p>7$, $p\ne47$, these evaluations and
Corollary~\ref{L7:sum81} give the binomial part of
Conjecture~4.17(ii):
\begin{equation}\label{L7:printed}
 -\frac9{40}F_{1/4,p}(256/81)
 \equiv\frac{45}{28}S_{4,p}
 \equiv-\frac{375}{752}\leg{-15}p S_{6,p}
 \equiv\frac{p^2}{B_p^2}
 \begin{cases}
 5/16,&r=3,\\
 45/256,&r=5,\\
 125/7744,&r=6
 \end{cases}\pmod{p^3}.
\end{equation}
The congruences involving the two signature-four sums and the
last expression remain valid at $47$.
The assertion involving the normalized signature-six sum fails there;
we give the exact computation at the end of the section.  The
unnormalized formula \eqref{L7:six-answer} has no such exception.

\subsection{Cartier coefficients}
\label{sec:hasse-evaluation}

The Cartier formula and its functoriality \cite{LSV} give
coefficient formulas for elliptic quotients and their derivatives in a
family. We also give the corresponding formula for a differential of
the second kind.

Let $k$ be a perfect field of odd characteristic $p$. For the elliptic curve over $k$
\[
 E:\quad y^2=x(x^2+ax+b),\qquad b(a^2-4b)\ne0,
\]
write $\omega=dx/y$, $\eta=x\,dx/y$, and
\[
 H(a,b)=[x^n](x^2+ax+b)^n,\qquad
 K(a,b)=[x^{n-1}](x^2+ax+b)^n.
\]
Then $\Car(\omega)=H^{1/p}\omega$ and
$\Car(\eta)=K^{1/p}\omega$. We use the convention
$\Car(c\xi)=c^{1/p}\Car(\xi)$; Cartier annihilates exact differentials
and commutes with pullback by separable maps.

The relation of $H$ and $K$ to the hypergeometric derivative is
given by Lemma~\ref{lem:hasse-normalization}.

\begin{proposition}\label{prop:cartier-extraction}
Let $\phi:C\longrightarrow E$ be a separable map of smooth curves.
Choose $k$-linearly independent rational differentials $\xi_1,\ldots,\xi_N$
on $C$ such that
\[
 \Car(\xi_j)=\sum_i M_{ij}^{1/p}\xi_i,
 \qquad \phi^*\omega=\sum_j u_j\xi_j.
\]
Here $M\in M_N(k)$ and $u\in k^N$. Then
\begin{equation}\label{eq:cartier-holomorphic-vector}
 (Mu)_i=H u_i^p\qquad(1\le i\le N).
\end{equation}

Suppose $H=0$ and that $\phi^*\eta$ has the form
\[
 \phi^*\eta=\sum_j v_j\xi_j+c\phi^*\omega+dG.
\]
Here $v\in k^N$, $c\in k$, and $G\in k(C)$. Then
\begin{equation}\label{eq:cartier-meromorphic-vector}
 \begin{gathered}
 (Mv)_i=K u_i^p\qquad(1\le i\le N),\\
 K^2=\frac{(Mv)_i(Mv)_j}{(u_i u_j)^p}
 \quad(u_i u_j\ne0).
 \end{gathered}
\end{equation}

Alternatively, suppose that in a family of such smooth quotients,
the coefficients of $\phi^*\omega$ and the entries of the Cartier
matrix are rational functions of a parameter $q$, regular at $q_0$.
Writing $H(q)$ for the Hasse coefficient of the elliptic quotient,
one has
\begin{equation}\label{eq:cartier-deformation-vector}
 H'(q_0)=
 \frac{(M'(q_0)u(q_0)+M(q_0)u'(q_0))_i}{u_i(q_0)^p}
 \quad\text{if }u_i(q_0)\ne0.
\end{equation}
If $H(q)=a(q)^nQ_{1/4,p}(t(q))$, $H(q_0)=0$, and
$a(q_0)t'(q_0)\ne0$, division by $a(q_0)^n t'(q_0)$
gives $Q_{1/4,p}'(t(q_0))$.
\end{proposition}
\begin{proof}
Apply Cartier to the pullback of $\omega$, use functoriality, and
compare coefficients after taking $p$th powers. This proves
\eqref{eq:cartier-holomorphic-vector}. When $H=0$, the exact term
and the multiple of $\omega$ in the second pullback have zero Cartier
image, giving \eqref{eq:cartier-meromorphic-vector}. For the family,
make the comparison over an algebraic closure of $k(q)$. Equation
\eqref{eq:cartier-holomorphic-vector} is then an identity in $k(q)$.
Its derivative is $(M'u+Mu')_i=H'u_i^p$, since $(u_i^p)'=0$.
This proves \eqref{eq:cartier-deformation-vector}.
\end{proof}

\subsection{The Hasse invariant and its derivative}

For $j\ge0$ write $T_j(a,b)=[x^j](x^2+ax+b)^j$, and put
\[
 N_p=T_{n-1}(21,112).
\]

\begin{proposition}\label{L7:coefficient}
For the primes of Theorem~\ref{L7:main},
$T_n(21,112)=U_p=0$ in $\mathbb F_p$, and
\begin{equation}\label{L7:coefficient-table}
 \begin{array}{c|c}
 p\bmod7&N_p/B_p\\ \hline
 3&16/7\\[1pt]
 5&-64/21\\[1pt]
 6&352/35
 \end{array}
 \qquad
 \frac{64}{63}Q_{1/4,p}'(64/63)
 =-\frac{21}{4}\leg p3 N_p
 \quad\text{in }\mathbb F_p.
\end{equation}
In particular $N_p$ and $Q_{1/4,p}'(64/63)$ are nonzero modulo $p$.
\end{proposition}

\begin{proof}
Consider the families
\begin{align*}
 K_q&=X^3Y+Y^3Z+Z^3X+qXYZ(X+Y+Z),\\
 E_q&:\quad v^2=4u^3+A(q)u^2+4B(q)u,\\
 A(q)&=q^2-2q+21,\qquad B(q)=q^2-q+7.
\end{align*}
In terms of the elementary symmetric polynomials $s_1=X+Y+Z$, $s_2=XY+YZ+ZX$, $s_3=XYZ$, set
\begin{equation}\label{L7:quotient}
 u=-\frac{s_2^2}{s_1s_3},\qquad
 v=\frac{s_2\{2s_1^2+(q-5)s_2\}}{s_1s_3}.
\end{equation}
These functions define a map $\phi_q:K_q=0\longrightarrow E_q$,
since
\[
 v^2-4u^3-A(q)u^2-4B(q)u
 =\frac{4s_2^2K_q(X^3Z+Z^3Y+Y^3X+qXYZs_1)}{s_1^3s_3^3}.
\]
On $Z=1$, write $f_q=x^3y+y^3+x+qxy(x+y+1)$.  Then
\[
 \begin{split}
 &u_x(f_q)_y-u_y(f_q)_x+s_1v\\
 &\qquad=\frac{s_2f_q}{s_1^2s_3^2}
   (3x^2y-x^2-xy^2+3xy-x+3y^2+3y).
 \end{split}
\]
Both displayed identities are polynomial identities after clearing the
indicated denominators.  On the curve, the second gives
\begin{equation}\label{L7:pullback}
 \phi_q^*(du/v)=-\frac{(x+y+1)\,dx}{(f_q)_y}.
\end{equation}
The curve $K_0=0$ is smooth for $p>3$, $p\ne7$: with nonzero
coordinates, its three gradient equations would imply $27=-1$, and
with a zero coordinate they force all coordinates to vanish.  Also $E_0$
is smooth, since $4u^2+21u+28$ has discriminant $-7$ and nonzero
constant term.  Thus the generic curves are smooth; the rational map
extends to their smooth projective models and is separable by
\eqref{L7:pullback}.

Define
\[
 h(q)=[u^{p-1}](4u^3+A(q)u^2+4B(q)u)^n
      =T_n(A(q),16B(q)).
\]
Put $e_0=(2,1,1)$, $e_1=(1,2,1)$, $e_2=(1,1,2)$, and
$\mathbf X=(X,Y,Z)$.  In the basis
$\omega_0=x\,dx/f_y$, $\omega_1=y\,dx/f_y$, $\omega_2=dx/f_y$,
the plane-curve Cartier formula is
\[
 \mathcal C(\omega_j)=\sum_{i=0}^2
    \bigl([\mathbf X^{pe_i-e_j}]K_q^{p-1}\bigr)^{1/p}\omega_i.
\]
This is \cite[Theorem~1.1]{LSV}: the operator
$\partial_x^{p-1}\partial_y^{p-1}$ applied to $f^{p-1}g$ selects
exponents congruent to $p-1$ in both variables.  The product of the two
factorials $(p-1)!$ is $1$ in characteristic $p$, giving precisely the
coefficient normalization above.  On $E_q$,
$\mathcal C(du/v)=h(q)^{1/p}du/v$.  Naturality of Cartier and
\eqref{L7:pullback}, followed by comparison of the $\omega_0$ coefficients
and taking $p$th powers, yield
\begin{equation}\label{L7:hasse-row}
 h(q)=\sum_{j=0}^2[\mathbf X^{pe_0-e_j}]K_q^{p-1}.
\end{equation}
We make this comparison over an algebraic closure of $\mathbb F_p(q)$.
Both sides belong to $\mathbb F_p[q]$, so \eqref{L7:hasse-row} is a
polynomial identity and may be differentiated in $q$. This is the
deformation case of Proposition~\ref{prop:cartier-extraction}.

The monomial attached to a triple $(a,b,c)$ in $K_0^j$ has exponents
$(3a+c,a+3b,b+3c)$ and coefficient $j!/(a!b!c!)$.
The inverse exponent map is
\[
 (a,b,c)=\frac1{28}(9i+j-3k,\,-3i+9j+k,\,i-3j+9k).
\]
For the three target monomials in \eqref{L7:hasse-row} at $q=0$, this
gives, respectively,
\[
 \left(\frac{4p-4}{7},\frac{p-1}{7},\frac{2p-2}{7}\right),\quad
 \left(\frac{4p-2}{7},\frac{p-4}{7},\frac{2p-1}{7}\right),\quad
 \left(\frac{4p-1}{7},\frac{p-2}{7},\frac{2p-4}{7}\right).
\]
Their integrality requires $p\equiv1,4,2\pmod7$, respectively.  Hence
$h(0)=0$ in the three classes under consideration.  Differentiating
\eqref{L7:hasse-row} gives
\[
 h'(0)=-\sum_{j,k=0}^2
        [\mathbf X^{pe_0-e_j-e_k}]K_0^{p-2}.
\]
The nonzero terms are:
\[
 \begin{array}{c|c|c}
 p\bmod7&(j,k)&(a,b,c)\\ \hline
 3&(0,2),(2,0)&(4m+1,m,2m)\\
 5&(0,1),(1,0)&(4m+2,m,2m+1)\\
 6&(1,2),(2,1)&(4m+3,m,2m+1).
 \end{array}
\]
Thus $h'(0)=-2/(a!m!c!)\ne0$, using $(p-2)!=1$ in $\mathbb F_p$.
Wilson's formula $1/a!=(-1)^{a+1}(p-1-a)!$ now gives
\[
 \frac{h'(0)}{B_p}=
 \begin{cases}
 -2(3m+1)=4/7,&r=3,\\
 2(3m+2)(3m+1)/(2m+1)=-16/21,&r=5,\\
 -2(3m+2)(3m+1)/(2m+1)=88/35,&r=6.
 \end{cases}
\]
The last equalities substitute $m=-r/7$ in $\mathbb F_p$.

The identities $\partial_aT_n=nT_{n-1}$ and
$a\partial_aT_n+2b\partial_bT_n=nT_n$, with $h(0)=0$, imply
\[
 h'(0)=\left(-2+\frac{16\cdot21}{2\cdot112}\right)nN_p
       =N_p/4.
\]
This evaluates $N_p$. To obtain the derivative, expand
\[
 h(q)=\sum_{k=0}^{\lfloor n/2\rfloor}
 \binom n{2k}\binom{2k}{k}A(q)^{n-2k}(16B(q))^k.
\]
Since $\binom n{2k}=\binom{4k}{2k}/16^k$ in $\mathbb F_p$, and
the remaining coefficients of $Q_{1/4,p}$ vanish modulo $p$, this is
\[
 h(q)=A(q)^nQ_{1/4,p}\left(\frac{64B(q)}{A(q)^2}\right)
       \quad\text{in }\mathbb F_p(q).
\]
At $q=0$ the argument is $64/63$ and its logarithmic derivative is
$-1/7+4/21=1/21$. Therefore $U_p=0$ and
\[
 h'(0)=21^{n-1}\frac{64}{63}Q_{1/4,p}'(64/63).
\]
Finally,
$\leg{21}p=\leg{-3}p\leg{-7}p=-\leg p3$.
Together with $h'(0)=N_p/4$, this proves the derivative formula
and its nonvanishing assertion.
\end{proof}

\subsection{Weighted congruences}

We apply \cite[Theorem~1]{LCDLNS} in the form stated in the proof
of Lemma~\ref{lem:CM-weighted-inputs}, verifying its CM,
good-reduction, and unit hypotheses at the level-seven parameters.

The classical normalizations are
\begin{align}
 \sum_{k\ge0}(65k+8)\frac{(4k)!}{(-3969)^k(k!)^4}
   &=\frac{9\sqrt7}{\pi},\label{L7:ram4}\\
 \sum_{k\ge0}(63k+8)\frac{(6k)!}{(-3375)^k(3k)!(k!)^3}
   &=\frac{5\sqrt{15}}{\pi}.\label{L7:ram6}
\end{align}
Both are listed in the signature-four and signature-six tables of
\cite[pp.~4--5]{LAlmkvistAycock}. We use the families
\eqref{eq:CM-families}.

To verify complex multiplication, the change $x=4u$, $y=4v$ identifies
$E_0$ with $y^2=x(x^2+21x+112)$; translation gives
\[
 E:\quad y^2=x^3-35x-98.
\]
Choose $s^2=-7$, $e=(-7+s)/2$ and $\alpha=(1+s)/2$.
Then $(e,0)\in E[2]$.  Translate $X=x-e$, so the equation is
$Y^2=X^3+aX^2+bX$ with $a=3e$, $b=3e^2-35$.
The map
\[
 (X,Y)\longmapsto
 (X+a+b/X,\,Y(1-b/X^2))
\]
is a degree-two isogeny to
$Y_1^2=X_1^3-2aX_1^2+(a^2-4b)X_1$ and preserves $dX/Y$.
Its short Weierstrass model has coefficients
\[
 140-15e^2=-35\alpha^4,\qquad
 280e-22e^3=-98\alpha^6.
\]
Scaling by $(x,y)\mapsto(x/\alpha^2,y/\alpha^3)$ therefore gives an
endomorphism of $E$ with differential multiplier $\alpha$.
As $\alpha^2-\alpha+2=0$, $E$ has CM by
$\mathbb Q(\sqrt{-7})$.  Its supersingularity at the primes in this
section follows already from $h(0)=0$ in Proposition~\ref{L7:coefficient}.

For \eqref{L7:ram4} take
$t_0=64/63$, $\lambda_4=-256/3969$, $a=65/8$.
The change $X=x/21$, $Y=y/(21\sqrt{21})$ takes
$y^2=x(x^2+21x+112)$ to $\widetilde E_4(t_0)$.
Its discriminant is $-4096/63^3$ and
$1-\lambda_4=(65/63)^2$.  Thus it has good supersingular reduction,
$\mathbb Q(\sqrt{1-\lambda_4})=\mathbb Q$, and the unit conditions exclude
only $p=5,13$ among our primes.  The theorem gives
\begin{equation}\label{L7:weight4}
 (65\theta+8)F_{1/4,p}(-256/3969)\equiv-8p\pmod{p^2}.
\end{equation}
For \eqref{L7:ram6}, take $\lambda_6=-64/125$ and $a=63/8$.
The curve $\widetilde E_6((1-3\sqrt{105}/25)/2)$ has short Weierstrass
coefficients
$-1/48$ and $\sqrt{105}/7200$.  If $v^2=-\sqrt{105}/420$, they
equal $-35v^4$ and $-98v^6$, so this curve is geometrically isomorphic
to $E$.  Its discriminant is $-1/3375$.  For $p>7$ all the scale
factors are units, the reduction is supersingular, and
$\mathbb Q(\sqrt{105})$ is unramified at $p$.
Both $a$ and $\lambda_6$ are units, and
$\left(\frac{1-\lambda_6}{p}\right)
=\left(\frac{105}{p}\right)=-\leg{-15}p$.  Hence
\begin{equation}\label{L7:weight6}
 (63\theta+8)F_{1/6,p}(-64/125)
       \equiv8\leg{-15}p p\pmod{p^2}
       \qquad(p>7).
\end{equation}
This congruence also holds at $47$.

\subsection{From the derivative to the congruences}

Assume first $p\ne5,13$. Since $U_p\equiv0\pmod p$,
Lemma~\ref{lem:finiteclausen} and its coefficientwise derivative
at $t_0$, together with Proposition~\ref{L7:coefficient}, give
\[
 S_{4,p}\equiv U_p^2,\qquad
 65(\theta F_{1/4,p})(\lambda_4)
 \equiv-\frac{21}{2}\leg p3 U_pN_p\pmod{p^2},
\]
because
$\left.\theta_t\log(4t(1-t))\right|_{t_0}=65$.
Combining this with \eqref{L7:weight4} yields
\begin{equation}\label{L7:ranktwo-product}
 \leg p3 U_pN_p\equiv\frac{16p}{21}\pmod{p^2}.
\end{equation}
Division by the unit $N_p$, using \eqref{L7:coefficient-table},
proves the first congruence of \eqref{L7:answers}.
Theorem~\ref{thm:defect} applies because $t_0$, $1-t_0$ and
$1-2t_0=-65/63$ are units. Since
$t_0(1-t_0)Q_{1/4,p}'(t_0)^2=-441N_p^2/1024$ in $\Fp$, it gives
\[
 S_{4,p}\equiv U_p^2+\frac{64p^2}{147N_p^2}\pmod{p^3}.
\]
Squaring \eqref{L7:ranktwo-product} shows that the last term is
$3U_p^2/4$ modulo $p^3$. This proves \eqref{L7:seven-fourths};
squaring the evaluated $U_p$ gives $a_r$ in the theorem.

For $p=5,13$, the summands $u_k$ of $U_p$ and $s_k$ of $S_{4,p}$
satisfy
\[
 u_0=s_0=1,\qquad
 \begin{aligned}
 u_{k+1}&=u_k\frac{4(4k+1)(4k+3)}{63(k+1)^2},\\
 s_{k+1}&=s_k\frac{8(4k+1)(2k+1)(4k+3)}{-3969(k+1)^3}.
 \end{aligned}
\]
All denominators for $k<p-1$ are units, and these recurrences give
\[
 \begin{array}{c|ccc}
 p&B_p&U_p\bmod p^2&S_{4,p}\bmod p^3\\ \hline
 5&1&20&75\\
 13&3&78&1859.
 \end{array}
\]
These residues verify \eqref{L7:answers} and
\eqref{L7:seven-fourths} at both primes.

\subsection{The congruence of signature six}

Choose $\xi^2=-7$.  The generating functions
\[
 \sum_{j\ge0}T_j(21,112)z^j=(1-42z-7z^2)^{-1/2}
       =\sum_{j\ge0}(-\xi)^jP_j(3\xi)z^j
\]
give $P_n(3\xi)=0$ and
$P_{n-1}(3\xi)^2=7N_p^2$.  The latter uses
$(-7)^{n-1}=1/7$ in $\mathbb F_p$.
The terminating quadratic Clausen identity is
\[
 P_n(v)^2=\sum_{k=0}^n
       \frac{(-n)_k(n+1)_k(1/2)_k}{(k!)^3}(1-v^2)^k.
\]
Reduction modulo $p$, with $-n=n+1=1/2$ in $\mathbb F_p$, gives
$F_{1/2,p}(1-v^2)=P_n(v)^2$.  At $v=3\xi$ the argument is $64$.
Using $(1-v^2)P_n'=n(P_{n-1}-vP_n)$ and differentiating the
polynomial identity twice, we obtain
\begin{equation}\label{L7:moment64}
 F_{1/2,p}(64)=(\theta F_{1/2,p})(64)=0,\qquad
 (\theta^2F_{1/2,p})(64)
   =-\frac{P_{n-1}(3\xi)^2}{504}=-\frac{N_p^2}{72}
 \quad\text{in }\mathbb F_p.
\end{equation}

At $z=64$, the prefactor in \eqref{L7:cubic} is $(-15)^n$,
the transformed argument is $\lambda_6$, and its logarithmic
derivative is $-6/5$. These quantities are units for $p>7$.
Equations \eqref{L7:moment64} and \eqref{L7:cubic} give
\[
 F_{1/6,p}(\lambda_6)=(\theta F_{1/6,p})(\lambda_6)=0,\qquad
 M_2:=(\theta^2F_{1/6,p})(\lambda_6)
      =-\leg{-15}p\frac{25N_p^2}{2592}\ne0
      \quad\text{in }\mathbb F_p.
\]
Indeed, applying $\theta^2$ to \eqref{L7:cubic} at this double
zero multiplies the transformed second moment by
$(-15)^n(-6/5)^2=\leg{-15}p 36/25$.
Corollary~\ref{thm:lift}, with \eqref{L7:weight6}, now gives
\[
 S_{6,p}M_2\equiv
 \frac{p^2}{2}\left\{\frac{64}{63^2}
       -\frac{(5/36)(-64/125)}{189/125}\right\}
 =\frac{376}{11907}p^2\pmod{p^3}.
\]
Consequently
\[
 \leg{-15}p S_{6,p}\equiv
       -\frac{12032p^2}{3675N_p^2}\pmod{p^3}.
\]
Substituting $N_p/B_p$ from \eqref{L7:coefficient-table} proves
\eqref{L7:six-answer}, completing the proof of Theorem~\ref{L7:main}.

\subsection{The sum with denominator \texorpdfstring{$81$}{81}}

\begin{corollary}\label{L7:sum81}
Let $p>7$ be prime with $p\equiv3,5,6\pmod7$.
With $S_{4,p}$ and $N_p$ as above,
\begin{equation}\label{L7:sum81-evaluation}
 \sum_{k=0}^{p-1}
 \frac{\binom{2k}{k}^2\binom{4k}{2k}}{81^k}
 \equiv-\frac{50}{7}S_{4,p}
 \equiv-\frac{3200p^2}{441N_p^2}\pmod{p^3}.
\end{equation}
Moreover,
\begin{equation}\label{L7:sum81-inverse-weight}
 \sum_{k=0}^{p-2}
 \frac{\binom{2k}{k}^2\binom{4k}{2k}}{81^k(k+1)}
 \equiv-\frac{21N_p^2}{128}\pmod p.
\end{equation}
\end{corollary}

\begin{proof}
Put $M_j=(\theta^jF_{1/4,p})(256/81)$ for $j=0,1,2$ and
$K=[x^{p-2}](x^3-35x-98)^n$. Work first in $\overline{\Fp}$.
Translation by $7$ gives $x(x^2+21x+112)$.
The Hasse coefficient is zero by Proposition~\ref{L7:coefficient};
hence translation preserves $K$, by the binomial argument in
\eqref{eq:648-translation}. Since $\partial_aT_n=nT_{n-1}$ and
$21^2-4\cdot112=-7$, Lemma~\ref{lem:hasse-normalization} gives
$K=7nN_p=-7N_p/2$.

Use the other root $e=(-7+\sqrt{-7})/2$ of this cubic, and put
$a=3e$, $b=3e^2-35$, $\Delta=a^2-4b$, and $t=4b/a^2$.
The relations $e^2+7e+14=0$ and $e^p=14/e$ give
\[
 4t(1-t)=\frac{256}{81},\qquad
 b^2\Delta^2=256e^8,\qquad
 a^{7-p}=\frac{729e^8}{14}.
\]
The translated cubic again has Hasse coefficient zero and coefficient
$K$ in degree $p-2$. Lemma~\ref{lem:hasse-normalization} and the first
two derivatives of the finite Clausen identity therefore give
\begin{equation}\label{L7:moment81}
 M_0=M_1=0,\qquad
 M_2=2\left(\frac{t(1-t)}{1-2t}\right)^2
       \frac{a^{7-p}K^2}{64b^2\Delta^2}
     =-\frac{9N_p^2}{400}\ne0
 \quad\text{in }\Fp.
\end{equation}

For the weighted congruence, use the same parameters over
$\Q(\sqrt{-7})$. The curve $\widetilde E_4(t)$ is obtained from
$E$ by this translation
and a scaling by units. Thus the CM and supersingularity calculation
above applies. The parameter $256/81$ and the weight $35/8$ are units
for $p>7$, and $\Q(\sqrt{1-256/81})=\Q(\sqrt{-7})$ is unramified
at $p$. The weight $35/8$ is given in
\cite[Table~2]{GuilleraRogers2014}.
Theorem~1 and Remark~2 of \cite{LCDLNS}, the latter allowing
$256/81>1$, now give
\begin{equation}\label{L7:weight81}
 35M_1+8M_0\equiv8p\pmod{p^2},
\end{equation}
since $\leg{1-256/81}{p}=\leg{-7}{p}=-1$.
Corollary~\ref{thm:binomial-lift}, with $D=256$ and $H=48$, yields
\[
 M_0M_2\equiv\frac{p^2}{2}
 \left(\frac{64}{1225}-\frac{48}{81-256}\right)
 =\frac{8p^2}{49}\pmod{p^3}.
\]
Division by \eqref{L7:moment81} proves the last expression in
\eqref{L7:sum81-evaluation}. The comparison with $S_{4,p}$ follows
from \eqref{L7:answers} and \eqref{L7:coefficient-table}.
Finally, \eqref{eq:binomial-integral-moment} for the third row gives
\[
 T(81)\equiv-\frac{2(81-256)}{48}M_2
 \equiv-\frac{21N_p^2}{128}\pmod p,
\]
proving \eqref{L7:sum81-inverse-weight}.
\end{proof}

Together with Theorem~\ref{L7:main}, this proves the three binomial
evaluations in \cite[Conjecture~4.17(ii)]{LSun2020}.
The comparison \eqref{L7:sum81-evaluation} also holds at $47$.

\subsection{The two cubic binomial sums}

Equation~\eqref{L7:moment64} also gives the two evaluations in
\cite[Conjecture~4.8(ii)]{LSun2020}.

The evaluation of the sum with denominator $k+1$ in
\eqref{L7:inverse-weight} gives the three cases modulo $p$ in the
first assertion of \cite[Conjecture~5.20]{LSun2022}; its case $p=3$
follows by direct summation.

\begin{corollary}\label{L7:cubic-sums}
Let $p>3$ be prime with $p\equiv3,5,6\pmod7$, and retain
$B_p=\binom{3\lfloor p/7\rfloor}{\lfloor p/7\rfloor}$. Then
\begin{equation}\label{L7:cubic-sums-evaluation}
 \begin{aligned}
 \sum_{k=0}^{p-1}\binom{2k}{k}^3
 &\equiv\frac{352}{9}(-1)^{(p-1)/2}
       \sum_{k=0}^{p-1}\frac{\binom{2k}{k}^3}{4096^k}\\
 &\equiv-\frac{p^2}{B_p^2}
 \begin{cases}
  11/4,&p\equiv3\pmod7,\\
  99/64,&p\equiv5\pmod7,\\
  25/176,&p\equiv6\pmod7
 \end{cases}\pmod{p^3}.
 \end{aligned}
\end{equation}
Moreover,
\begin{align}
 \sum_{k=0}^{n}\frac{\binom{2k}{k}^3}{k+1}
 &\equiv\frac16\sum_{k=0}^{n}\frac{\binom{2k}{k}^3}{(k+1)^2}
 \equiv-\frac{7N_p^2}{64}\pmod p,
 \label{L7:inverse-weight}\\
 \sum_{k=0}^{n}k\binom{2k}{k}^3
 &\equiv\sum_{k=0}^{n}\frac{k\binom{2k}{k}^3}{4096^k}
 \equiv0\pmod p,\notag\\
 \sum_{k=0}^{n}k^2\binom{2k}{k}^3
 &\equiv(-1)^n\sum_{k=0}^{n}\frac{k^2\binom{2k}{k}^3}{4096^k}
 \equiv-\frac{N_p^2}{72}\pmod p,\notag\\
 \sum_{k=0}^{n}\frac{\binom{2k}{k}^3}{4096^k(k+1)}
 &\equiv7(-1)^nN_p^2\pmod p,\notag\\
 \sum_{k=0}^{n}\frac{\binom{2k}{k}^3}{4096^k(k+1)^3}
 &\equiv512+168(-1)^nN_p^2\pmod p.\notag
\end{align}
\end{corollary}

\begin{proof}
Take $C_k=\binom{2k}{k}^3$ in the notation of
Section~\ref{sec:binomial-lifting}.
Equation~\eqref{L7:moment64} and the coefficient reversal identity
\eqref{C49:reciprocal}, with $64^n=1$ in $\Fp$, give
\[
 \begin{gathered}
 S_0(1)=S_1(1)=S_0(4096)=S_1(4096)=0,\\
 S_2(1)=-N_p^2/72,\qquad
 S_2(4096)=-(-1)^nN_p^2/72
 \qquad\text{in }\Fp.
 \end{gathered}
\]
Sun's moment identity \cite[Lemma~2.2]{Sun2026ProductsII} gives
\begin{equation}\label{L7:inverse-weight-moments}
 T(1)\equiv-\frac{7N_p^2}{64},\qquad
 T(4096)\equiv7(-1)^nN_p^2\pmod p.
\end{equation}
Both values are nonzero by Proposition~\ref{L7:coefficient}.
Sun's product congruence \cite[Theorem~2.1]{Sun2026ProductsII}
reduced modulo $p^2$ now shows that $S_0(1)$ and $S_0(4096)$
vanish modulo $p^2$.

The weighted congruences of Z.-W.~Sun
\cite[Theorem~1.4, equation~(1.13)]{LSunZW2015} and
Osburn--Zudilin \cite[Theorem~1.1]{LOsburnZudilin} are
\begin{equation}\label{L7:weights-cubic}
 21S_1(1)+8S_0(1)\equiv8p,\qquad
 42S_1(4096)+5S_0(4096)\equiv5(-1)^n p\pmod{p^2}.
\end{equation}
They apply to our sums because $p^3\mid\binom{2k}{k}^3$ for
$n<k<p$.  Since $p\ne3,7$, substituting the resulting values of
$S_1(1)$ and $S_1(4096)$ into Sun's product congruence yields
\[
 \begin{aligned}
 S_0(1)T(1)&\equiv
 \left(1+\frac{63}{16}\frac{64}{441}\right)p^2
 =\frac{11p^2}{7},\\
 S_0(4096)T(4096)&\equiv
 \left(1-252\frac{25}{1764}\right)p^2
 =-\frac{18p^2}{7}\pmod{p^3}.
 \end{aligned}
\]
Division by \eqref{L7:inverse-weight-moments} gives
\[
 S_0(1)\equiv-\frac{704p^2}{49N_p^2},\qquad
 S_0(4096)\equiv-\frac{18(-1)^n p^2}{49N_p^2}\pmod{p^3}.
\]
Substitution of \eqref{L7:coefficient-table} proves
\eqref{L7:cubic-sums-evaluation}.

The congruences with weights $k$ and $k^2$ were obtained at the
start of the proof. Applying \eqref{eq:cubic-inverse-powers} with
$M=1,4096$ to \eqref{L7:inverse-weight-moments} gives the remaining
assertions.

For the binomial form of \eqref{L7:inverse-weight}, factorial
cancellation and \eqref{L7:coefficient-table} give
\[
 N_p^2\equiv\frac{64}{49}
 \begin{cases}
  \binom{\lfloor3p/7\rfloor}{\lfloor p/7\rfloor}^{\!2},
       &p\equiv3\pmod7,\\[4pt]
  \binom{\lfloor6p/7\rfloor}{\lfloor2p/7\rfloor}^{\!2},
       &p\equiv5\pmod7,\\[4pt]
  \binom{\lfloor3p/7\rfloor}{\lfloor p/7\rfloor+1}^{\!2},
       &p\equiv6\pmod7
 \end{cases}\pmod p.
\]
In the middle case, $p=7m+5$, and reduction of the top index gives
\[
 \binom{6m+4}{2m+1}\equiv-\binom{3m+1}{m}
 \equiv4\binom{3m+2}{m}\pmod p,
\]
where the second step uses $(2m+2)/(3m+2)\equiv-4\pmod p$.
For $p=7m+6$ we have $\binom{3m+2}{m+1}=2\binom{3m+2}{m}$.
These identities put \eqref{L7:inverse-weight} in the form of
\cite[Conjecture~5.20]{LSun2022}. The binomial coefficients
are units at all applicable primes, including $5$ and $13$.
\end{proof}

\subsection{The exceptional normalization at \texorpdfstring{$47$}{47}}

To verify the failure asserted after \eqref{L7:printed}, let $a_k$ be
the $k$th term of $S_{6,47}$.  The recurrence
\[
 a_0=1,\qquad
 a_{k+1}=a_k\frac{24(6k+1)(2k+1)(6k+5)}{-3375(k+1)^3}
\]
has unit denominators for $0\le k<46$.  It gives the following exact
block sums modulo $47^4=4879681$:
\[
 \begin{array}{c|rrrrrr}
 k&0\!:\!7&8\!:\!15&16\!:\!23&24\!:\!31&32\!:\!39&40\!:\!46\\ \hline
 \sum a_k&1132230&1223692&2545849&872555&3985036&2907044.
 \end{array}
\]
The first five entries sum to $2\cdot47^4$ and the last is
$28\cdot47^3$, so $S_{6,47}\equiv28\cdot47^3\pmod{47^4}$.
Since $\leg{-15}{47}=1$ and $B_{47}=\binom{18}{6}\equiv-1\pmod{47}$,
\[
 -\frac{375}{752}S_{6,47}\equiv37\cdot47^2,
 \qquad
 \frac{45}{256}\frac{47^2}{B_{47}^2}\equiv29\cdot47^2
 \pmod{47^3}.
\]
Their difference is $8\cdot47^2$.  Thus the exclusion of $47$ is
necessary in the normalized formula.  The unnormalized result gives
$S_{6,47}\equiv0\pmod{47^3}$.

\filbreak
\section{Local roots at the arithmetic parameters}
\label{sec:arithmetic-roots}

The congruences proved above also determine the fields of the nearby
roots at each parameter used in the applications.

\begin{corollary}[Local roots]
\label{cor:arithmetic-roots}
For each row of the following table, let $p$ be a prime satisfying the
indicated conditions, and let $K/\Q_p$ be the unramified quadratic
extension:
\[
\begin{array}{c|c|l|r}
 s&\lambda&\text{conditions on }p&d\\ \hline
 1/4&32/81&p>7,\ p\equiv3\pmod4&6\\[2pt]
 1/6&8/1331&p>3,\ p\equiv3\pmod4,\ p\ne7,11&30\\[2pt]
 1/2&4&p>3,\ p\equiv2\pmod3&-3\\[2pt]
 1/2&1/4&p>3,\ p\equiv2\pmod3&3\\[2pt]
 1/4&-16/9&p>5,\ p\equiv2\pmod3&-3\\[2pt]
 1/6&4/125&p>5,\ p\equiv2\pmod3,\ p\ne11&5\\[2pt]
 1/2&64&p>3,\ p\equiv3,5,6\pmod7&-7\\[2pt]
 1/2&1/64&p>3,\ p\equiv3,5,6\pmod7&7\\[2pt]
 1/4&256/81&p>7,\ p\equiv3,5,6\pmod7&-21\\[2pt]
 1/4&-256/3969&p>3,\ p\equiv3,5,6\pmod7,\ p\ne5,13&-3\\[2pt]
 1/6&-64/125&p>7,\ p\equiv3,5,6\pmod7&-105\\[2pt]
 1/4&-1/4&p\equiv11,13,17,19\pmod{20}&-15\\[2pt]
 1/3&2/27&p>5,\ p\equiv2\pmod3&1
\end{array}
\]
The polynomial $F_{s,p}$ has exactly two roots in
$\lambda+p\mathcal O_K$. Their difference has valuation one.
Both roots belong to $\Q_p$ if $\leg dp=1$; if $\leg dp=-1$,
they are exchanged by the nontrivial automorphism of $K/\Q_p$.
In the last row both roots belong to $\Q_p$, and exactly one satisfies
\[
 \alpha\equiv\frac2{27}\pmod{p^2}.
\]
The other root $\beta$ satisfies $\vp(\beta-2/27)=1$.
\end{corollary}

\begin{proof}
The arithmetic evaluations in
Sections~\ref{sec:coefficient-applications}--\ref{L7:section} show that
$F_{s,p}(\lambda)\equiv0\pmod p$ at all the listed parameters.
The prime restrictions ensure that $\lambda(1-\lambda)$ and
$c'=s(1-s)$ are units. Each row satisfies
$s(1-s)\lambda(1-\lambda)\in d(\Zp^\times)^2$; for example,
the parameter $256/81$ gives $-21(20/81)^2$.
Corollary~\ref{cor:padic-splitting} therefore gives the splitting
and separation assertions.

For the last row, put $\lambda=2/27$. Corollary~\ref{C1458:vanishing}
gives $F_{1/3,p}(\lambda)/p^2=0$ in $\Fp$. By
\eqref{C1458:weighted},
\[
 \frac{F_{1/3,p}'(\lambda)}p
 \equiv\frac{2(-1)^{(p-1)/2}}{15\lambda}\ne0\pmod p.
\]
Thus the local quadratic of Theorem~\ref{thm:quadratic-lift} is
$AX^2+BX$ with $A,B\ne0$. Its distinct roots are $0$ and $-B/A$.
Their unique Hensel lifts yield, respectively, a root in
$\lambda+p^2\Zp$ and a root whose difference from $\lambda$ has
valuation one.
\end{proof}

\section*{Acknowledgment of AI assistance}

OpenAI's ChatGPT was used in developing and checking arguments,
locating and comparing references, performing symbolic and finite
computations, and drafting and editing the manuscript.
The authors are responsible for the mathematical content and final text.

\clearpage
\raggedbottom

\end{document}